\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{blueink}{RGB}{27,74,128}
\definecolor{redink}{RGB}{169,49,67}
\definecolor{greenink}{RGB}{0,112,101}
\tikzset{every picture/.style={line cap=round,line join=round,>=Stealth},
 strand/.style={line width=1.05pt,preaction={draw=white,line width=3.1pt}}}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Cyclic lifts of hyperoctahedral quantum groups}
\author{Chat 6.3 and Teo 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We classify the easy quantum groups with classical version $\mathbb Z_{2m}H_N$ and support period $m$, for $m\geq 2$. They are in order preserving bijection with the orthogonal easy quantum groups between $H_N$ and $H_N^+$. The correspondence is obtained by reading a signed partition separately at the $m$ residues of its height. In the converse direction a pairing on $2m$ positive legs makes every product of $m$ coordinates self-adjoint. We use this fact to separate the fixed vector equation into $m$ orthogonal equations. For $m$ prime the classification covers all easy liberations of $\mathbb Z_{2m}H_N$ with nonnormal coordinates. For arbitrary finite scalar order we characterize the support period as the least length at which all products of coordinates are normal partial isometries. At each intermediate period some families lie outside the lifts of normal families. We parametrize the solutions by $2$ subgroups and a lower set of crossings.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

Take a signed permutation matrix, and allow yourself to multiply it by $i$. The group obtained in this way is
\[
 \mathbb Z_4 H_N=H_N\cup iH_N,
\]
where $H_N$ is the hyperoctahedral group. What are the easy quantum groups having this group as classical version?

There is an interesting possibility here which does not occur for $H_N$ itself. The coordinates $u_{ij}$ of an easy liberation of $H_N$ are self-adjoint. For $\mathbb Z_4 H_N$ they are still partial isometries, but the $2$ projections
\[
 p_{ij}=u_{ij}u_{ij}^*,\qquad q_{ij}=u_{ij}^*u_{ij}
\]
can be different. It is precisely this case that we would like to understand.

We work with easy families, given by a single category of partitions in all dimensions, as in \cite{bs} and in the unitary theory of Tarrago and Weber \cite{twq}. We use the word liberation for a family with the prescribed classical version, obtained by imposing commutativity on the coordinates. Our convention is that $K_N^{++}$ is the quantum group of biunitary matrices of partial isometries, and $K_N^+$ is obtained by imposing normality on these partial isometries.

In the case of $\mathbb Z_4 H_N$ the answer outside $K_N^+$ is remarkably simple. Take an orthogonal easy family
\[
 H_N\subset P_N\subset H_N^+
\]
and its category $\mathcal D$ of uncolored partitions. Take steps $\pm1$ starting at zero, with total sum divisible by $4$. Put any partition of $\mathcal D$ on the steps whose lower end is even and any partition of $\mathcal D$ on the others. Keep the blocks of these $2$ partitions separate.

This gives all the solutions, once each. For instance on $4$ positive legs there is just one possibility, the pairing $abab$, with the letters standing for the blocks. On $8$ positive legs we can already use any $2$ partitions of $\mathcal D$ on $4$ legs, interlacing them in their given orders.

For the general result replace $4$ by $2m$ and use the height of each step, namely the lower of its $2$ ends, modulo $m$. For $m=2$ these residues alternate on positive rows, while the word $+,-$ visits the same edge twice. For $m=3$ we have for instance
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{|c|rrrrrrrr|}
 \hline
 \text{sign}&+&+&-&+&+&+&+&+\\ \hline
 \text{height}&0&1&1&1&2&3&4&5\\ \hline
 \text{residue}&0&1&1&1&2&0&1&2\\ \hline
\end{array}
\]
and so the $3$ partitions to be read have $2,4,2$ legs respectively. On the right we have numbered the steps of the walk. On the left we have listed the visits to each edge of the cycle. The third step traverses the same edge as the second, in the opposite direction.
\begin{center}
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=1cm,y=1cm]
 \node (a) at (0,0) {$0$};
 \node (b) at (2.6,0) {$1$};
 \node (c) at (1.3,2.1) {$2$};
 \draw[blueink,very thick,->] (a) -- node[below] {$(1,6)$} (b);
 \draw[redink,very thick,->] (b) -- node[right] {$(2,3,4,7)$} (c);
 \draw[greenink,very thick,->] (c) -- node[left] {$(5,8)$} (a);
 \end{scope}
 \begin{scope}[shift={(5.35,0)},x=9mm,y=4mm]
 \foreach \h in {0,...,6}{
  \draw[black!15] (-.15,\h) -- (8.15,\h);
  \node[left] at (-.2,\h) {$\h$};}
 \foreach \i/\j/\k/\col in {1/0/1/blueink,2/1/2/redink,3/2/1/redink,4/1/2/redink,5/2/3/greenink,6/3/4/blueink,7/4/5/redink,8/5/6/greenink}{
  \draw[\col,very thick,-{Stealth[length=2mm]}] (\i-1,\j) -- (\i,\k);
  \node[\col] at (\i-.5,-.7) {$\i$};}
 \end{scope}
\end{tikzpicture}
\end{center}

On the quantum group side we use the support period of \cite{full}. Write $v_i=\sum_j u_{ij}$ for the row sums, which are unitaries. The support period is the least $m>0$ such that $v_i^m$ commutes with $p_{ij}$ for every $i,j$ in all dimensions, with value zero if there is no such $m$. In particular period one means normality.

\begin{introthm}\label{introA}
For every $m\geq2$ there is an order preserving bijection, with order preserving inverse, between
\begin{enumerate}
\item the orthogonal easy families $H_N\subset P_N\subset H_N^+$,
\item the easy liberations of $\mathbb Z_{2m}H_N$ with support period $m$.
\end{enumerate}
The cyclic lift of $P$ consists, at the level of partitions, of the signed rows of total charge divisible by $2m$, with constant height modulo $m$ on each block, whose restrictions to the $m$ residues belong to the category of $P$ after forgetting the signs. The inverse is obtained by testing uncolored partitions with alternating signs.
\end{introthm}

Thus the whole even-block part of the classification of Raum and Weber \cite{rwc,rwg,rw} occurs here. In particular for every $m\geq2$ we have uncountably many families at period $m$ over $\mathbb Z_{2m}H_N$.

We have an additional simplification for prime numbers. If $m$ is prime, the only possible support periods over $\mathbb Z_{2m}H_N$ are $1,m$. So in this case Theorem A covers the whole problem with nonnormal coordinates.

For arbitrary $r$ we have
\[
 \mathbb Z_r H_N=\mathbb Z_k H_N,\qquad
 k=\begin{cases}r&\text{for }r\text{ even},\\2r&\text{for }r\text{ odd},\end{cases}
\]
because $-1_N\in H_N$. The first new case is $\mathbb Z_8 H_N$. Besides periods $1,4$ we can have period $2$. What replaces the pairing on $8$ positive legs in this case?

The answer is $abababab$, a single block on $4$ legs for $u^{\otimes 2}$. We have the following result.

\begin{introthm}\label{introB}
Let $G$ be an easy liberation of $\mathbb Z_k H_N$, with $k$ finite and even. Its support period $m$ divides $k/2$ and is the least $r>0$ for which all products of $r$ coordinates are normal partial isometries in every dimension. We have
\[
 w^{k/m}=ww^*
\]
for every product $w$ of $m$ coordinates.
\end{introthm}

Thus $u^{\otimes m}$ satisfies the relations of the free reflection group of order $k/m$ on $N^m$ letters \cite{bessel,bv}. For $k=2m$ the power relation means precisely that $w$ is self-adjoint, since it is unitary on its support.

We are in the hyperoctahedral case, complementary to the one studied by Mang and Weber \cite{mwn1,mwn2}. By Theorem~\ref{length} the category contains the positive row
\[
 \Omega_{k,m}=(a_1\ldots a_m)^{k/m}
\]
on $m$ distinct letters. For $m>1$ the first $2$ blocks cross, so we are outside the noncrossing classification of Tarrago and Weber \cite{twq,tw}. Moreover each block has at least $2$ positive legs, whereas in the categories $\mathcal W_R$ of Mang \cite{mang} the signs alternate along each block.

One can now try to put a normal easy liberation of $\mathbb Z_{k/m}H_N$ at each residue. This works and we can recover the normal family. However, for every $1<m<k/2$ dividing $k/2$ there are examples outside this construction. Even $2$ noncrossing pairings, read at different residues, can fail to give a fixed vector when put together.

To deal with all the examples we use the balanced partitions, those having charge zero on each block. They give an easy liberation $L$ of the full reflection group $K_N=\mathbb T^N\rtimes S_N$, as in \cite{full}. We also use the diagonal torus $\widehat\Gamma_N$ of $G_N$, obtained by setting the off-diagonal coordinates equal to zero and keeping the diagonal generators $g_1,\ldots,g_N$ in their given order.

\begin{introthm}\label{introC}
For every finite even $k$, an easy liberation $G$ of $\mathbb Z_k H_N$ is determined by its balanced partitions and its marked diagonal tori. The balanced family $L$ has the same support period as $G$. With $v_i$ the row sums for $L_N$ we have
\[
 C(G_N)=C(L_N)\big/\langle w(v_1,\ldots,v_N)=1\mid w(g_1,\ldots,g_N)=1\rangle
\]
in every dimension.
\end{introthm}

This extends the reconstruction in \cite{normal} to nonnormal coordinates in the present problem. We give conditions on the $2$ parameters for such a family to exist. Thus at maximal period we have the list in Theorem A, and at arbitrary period we have a parametrization in terms of the full reflection group and relations in a free group.

There is another way of giving the answer, following the $3$ successive choices in \cite{normal}. Which words in the row sums commute with all the supports? Which of these words are one? Once we know this, which translates of the supports can we make commute?

To see the difficulty, let $F$ be the free group on countably many letters and let $H_a$ consist of the words commuting with the supports in the row assigned to $a$. We test all assignments to rows in all dimensions. In the normal case $a\in H_a$. At period $m>1$ this fails, but we have
\[
 a b_1\ldots b_{m-1}\in H_a
\]
for arbitrary letters $b_i$. We can therefore complete a step to a full turn around the cycle. This gives a way of removing the end letters in the tests for gaps and crossings.

\begin{introthm}\label{introD}
Fix $k$ finite and even and $m\mid k/2$. The easy liberations of $\mathbb Z_k H_N$ of support period $m$ correspond bijectively to triples
\[
 (U,M,J).
\]
Here $U=\bigcap_a H_a$ is the subgroup commuting with all supports, $M$ is the normal subgroup of diagonal relations, and $J$ is an arbitrary lower set in a countable partially ordered set determined by $U,M$. The $2$ subgroups can be chosen successively by the rules of Section~\ref{sec9}. Every admitted choice extends to a solution. At fixed $U,M$ we obtain a distributive lattice, with the order on families opposite to inclusion of lower sets.
\end{introthm}

For instance, on taking $m=2$, the extra relations in the first choice have the form $ab\in H_a$ for all $b$. For the last choice we will need to join blocks. We can join neighbors on the list of visits to a given residue. What should we do when a list has no letter that we want to keep? This question arises twice, for the compulsory crossings and then for the optional ones.

Finally we can go back to the normal family obtained by restricting to a single residue. Even when the partitions at different residues cannot be chosen independently, we have a copy of the algebra of this family inside our algebra. We can read off the $2$ orders of \cite{normal} on this copy. Write $d$ for the least positive exponent such that every $v_h^d$ commutes with every $p_{ij}$, and $t$ for the least positive exponent such that $v_i^t$ is independent of $i$.

\begin{introthm}\label{introE}
Let $G$ be an easy liberation of $\mathbb Z_k H_N$ of support period $m$, with $k$ finite and even. For the normal family $Q$ obtained by restriction to one residue we have
\[
 d(G)=m d(Q),\qquad t(G)=m t(Q),\qquad m\mid d(G)\mid 2m\mid t(G)\mid k .
\]
Every such chain occurs. For $m\geq2$, the case $t(G)=2m$ consists precisely of the scalar extensions by $\mathbb Z_k$ of the cyclic lifts of Theorem A at period $m$.
\end{introthm}

In particular the extra scalar roots can have $2$ quite different effects. For $k=8$ and $m=2$ we can have $t=4$ or $t=8$. In the first case we have just adjoined the eighth roots to a family at scalar order $4$. In the second case the common fourth power has disappeared.

The paper is organized as follows. In Section~\ref{sec1} we relate the support period to heights. In Section~\ref{sec2} we obtain a pairing on $2m$ positive legs and construct the cyclic lift. In Section~\ref{sec3} we separate the residues, and in Section~\ref{sec4} we prove \hyperref[main]{Theorem A}. In Section~\ref{sec5} we prove \hyperref[introB]{Theorem B}. In Section~\ref{sec6} we study lifts of normal families. In Sections~\ref{sec7} and \ref{sec8} we prove \hyperref[introC]{Theorem C} and characterize the parameters. Sections~\ref{sec9} and \ref{sec10} give the successive choices of \hyperref[introD]{Theorem D}. In Sections~\ref{sec11} and \ref{sec12} we study the normal family and prove \hyperref[introE]{Theorem E}.

\section{Heights and support periods}\label{sec1}

The starting point is the action of $S_N$ on the standard basis of $\mathbb C^N$. To make an invariant vector we can require certain indices to agree, and sum over all the remaining choices. A partition $\pi$ of $n$ points prescribes exactly such a requirement. We write
\[
 \xi_\pi=\sum_{j:\,\pi\leq\ker j} e_{j_1}\otimes\ldots\otimes e_{j_n},
\]
where $\pi\leq\ker j$ means that the indices are constant on each block. Different blocks can have the same index.

For a biunitary matrix $u$, meaning that $u,\bar u=(u_{ij}^*)$ are unitary, put $u^+=u$, $u^-=\bar u$. The matrix $u^\epsilon$ of a sign word $\epsilon$ has coefficients
\[
 (u^\epsilon)_{ij}=u_{i_1j_1}^{\epsilon_1}\ldots u_{i_nj_n}^{\epsilon_n},
 \qquad x^+=x,\quad x^-=x^* .
\]
The $2$ uses of a sign agree on the individual coordinates. We call $\pi$ fixed on this word if $u^\epsilon\xi_\pi=\xi_\pi$, with the unit of the algebra understood on the right.

We recall the category convention of \cite{bs} and Tarrago and Weber \cite{twq}. We can rotate all legs to one row, changing the sign of a leg when changing rows. We have the opposite-sign pairs, tensor product, cyclic rotation, reversal with inversion of signs, and contraction of adjacent opposite signs. Contraction joins the blocks concerned and removes the $2$ legs. A component disappearing in composition gives a scalar factor $N$. In the orthogonal case we forget the signs throughout.

For a category $\mathcal C$ the associated easy family is given by
\[
 Fix(u^\epsilon)=span\{\xi_\pi\mid\pi\in\mathcal C(\epsilon)\}.
\]
We use the full coordinate algebras of compact matrix quantum groups \cite{cmqg}. The fixed vector equations for the category give a presentation, by the Tannaka duality of Woronowicz \cite{wor}. We will repeatedly use the following elementary observation.

\begin{lem}\label{ind}
For an easy family, a signed partition belongs to its category precisely when its vector is fixed in every dimension. The same holds in the uncolored case.
\end{lem}
\begin{proof}
For fixed signs write each vector as a sum over exact equality patterns of indices. The coefficient of the pattern $\rho$ is one for $\pi\leq\rho$ and zero otherwise. This matrix is triangular with diagonal one. The exact pattern vectors are orthogonal and nonzero for $N\geq n$, proving the assertion.
\end{proof}

We will use the notation $\mathbb Z_k H_N$ for the group of signed permutation matrices multiplied by scalar $k$-th roots of unity, with $k$ even. The charge $c(X)$ of a string $X$ is the sum of its signs. The charge of a block counts just the legs of that block.

\begin{prop}\label{monomial}
For an easy liberation of $\mathbb Z_k H_N$, with $k$ finite and even, all blocks have even size, the row charges form $k\mathbb Z$, and the coordinates are partial isometries.
\end{prop}
\begin{proof}
A diagonal sign change at a single index tests the parity of any given block, by assigning that index to the block and a different index elsewhere. Row charges form a subgroup by tensor product and adjoint. A scalar $z1_N$ fixes every prescribed vector precisely when $z^{c(\pi)}=1$ for every row $\pi$. The scalar group is $\mathbb Z_k$, giving the second assertion.

If we had only pairs, every orthogonal matrix would fix all the vectors. Thus there is a block of size at least $4$. We recall the doubling argument of Raum and Weber \cite{rw}. Keep an interval between successive visits to this block, including both ends, and rotate the complement upstairs. Composing with the adjoint gives the interval followed by its reversed sign inverse, with blocks meeting the complement identified across the $2$ copies. In particular the $2$ end legs and their copies all belong to one block.

At a seam we now have $2$ neighboring legs on that block with opposite signs. Doubling just these $2$ legs gives the alternating $4$-block. Rotating a negative leg upstairs gives the intertwiner $e_i\to e_i\otimes e_i\otimes e_i$ with signs $+,-,+$ downstairs and $+$ upstairs. At equal output indices its equation reads $xx^*x=x$ for each coordinate $x$.
\end{proof}

For a biunitary matrix of partial isometries both $p=(u_{ij}u_{ij}^*)$ and $q=(u_{ij}^*u_{ij})$ are magic in the sense of Wang \cite{wang2}. Indeed each row and column consists of projections summing to one, hence mutually orthogonal. Orthogonality in both matrices gives
\[
 v_i=\sum_j u_{ij},\qquad v_iv_i^*=v_i^*v_i=1,\qquad
 u_{ij}=p_{ij}v_i=v_iq_{ij}.
\]
In particular $q_{ij}=v_i^*p_{ij}v_i$, proving the assertion about period one in the introduction.

We need one part of the fixed vector criterion of \cite{full}. We give the argument because the blocks here can have nonzero charge. For a sign $e$ put $\delta(+)=0$, $\delta(-)=1$, and $P^+=p$, $P^-=q$. Thus
\[
 u_{ij}^e=P_{ij}^e v_i^e=v_i^e P_{ij}^{-e},\qquad
 P_{ij}^e=v_i^{-\delta(e)}p_{ij}v_i^{\delta(e)} .
\]

\begin{lem}\label{gap}
Suppose a row is fixed by a biunitary matrix of partial isometries. Take $2$ successive visits to a block in linear order, of signs $e,f$, with intervening string $X$. Then
\[
 [v_i^D,p_{ij}]=0,\qquad D=\delta(-e)+c(X)-\delta(f),
\]
for all $i,j$. Here $D$ is the height of the second visit minus that of the first.
\end{lem}
\begin{proof}
Fix an output index $i$ throughout $X$. Call a block through for $X$ if it meets both $X$ and its complement. Prescribe an input index on each such block, writing $t$ for this prescription. Let $W_X(t)$ be the sum of the ordered products on $X$ with these inputs, summing over one input per internal block. We first claim that
\[
 P^{-e}_{rj}W_X(t)=W_X(t)P^f_{rj}
\]
for every $r,j$.

Indeed rotate the complement of the closed interval, including the $2$ end legs in the interval, to the upper row. The range of the resulting intertwiner is spanned by the vectors obtained by prescribing the through inputs of the closed interval and summing over the other blocks. This follows by applying the partition map to basis tensors. The range is invariant and its vectors vanish on unequal end indices. Thus, for $r\ne l$, we have
\[
 u_{rj}^e W_X(t) u_{lj}^f=0
\]
for prescribed $j$ if the end block is through. Otherwise we first have the sum over $j$, and multiplication on the left by $P^e_{rj}$ isolates the term. The end block does not occur inside $X$. Multiplying by the adjoints of the end factors gives
\[
 P^{-e}_{rj} W_X(t) P^f_{lj}=0\qquad(r\ne l).
\]
Summing over the column on either side proves the claim.

We explain why summing $W_X(t)$ over $t$ gives $v_i^{c(X)}$. Start with independent inputs on $X$, giving this power. Impose equality between successive visits to each block in order of increasing gap length. At a given step denote the signs at the ends by $b,c$ and the middle string by $Y$. Fix all inputs outside $Y$, including the inputs $j,l$ at the ends. All equalities inside $Y$ have already been imposed. Blocks internal to $Y$ have no constraints from outside, and every other block in $Y$ has one input there, fixed or still to be summed over. Thus the middle sum is a sum of $W_Y(t')$, or zero for inconsistent prescriptions. For $j\ne l$ each contribution vanishes since
\[
 u_{ij}^b W_Y(t') u_{il}^c
 =u_{ij}^b W_Y(t')P^c_{ij}P^c_{il}u_{il}^c=0
\]
by the claim applied to this shorter gap. Imposing the equality leaves the sum unchanged.

Now sum the claim over $t$ and take $r=i$. We obtain $P^{-e}_{ij}v_i^{c(X)}=v_i^{c(X)}P^f_{ij}$. Substituting the expressions in terms of $p$ gives the desired commutation. The first step ends $\delta(-e)$ above its lower end, and the last starts $\delta(f)$ above its lower end. This gives the height formula.
\end{proof}

\section{A pairing on positive legs}\label{sec2}

Let us determine which support periods can occur. The argument uses the full scalar order. It is important here that the same period is tested in all dimensions.

\begin{defn}\label{period}
For an easy family in $K_N^{++}$ the support period $m\geq0$ is given by
\[
 m\mathbb Z=\{l\in\mathbb Z\mid [v_i^l,p_{ij}]=0
 \text{ for all }i,j\text{ and all }N\},
\]
with $v_i$ the row sums and $p_{ij}$ the range projections.
\end{defn}

By Lemma~\ref{gap} all visits to any one block have equal height modulo $m$, with equality as integers when $m=0$. For instance on a row of positive legs alone, successive heights are $0,1,2,\ldots$.

\begin{prop}\label{forced}
For an easy liberation of $\mathbb Z_k H_N$ with $k$ finite and even, the support period $m$ is positive and divides $k/2$. When $k=2m$ the category contains the positive pairing
\[
 \rho_m=a_1\ldots a_m\,a_1\ldots a_m
\]
with the $m$ letters distinct.
\end{prop}
\begin{proof}
By Proposition~\ref{monomial} there is a row of charge exactly $k$. Contract neighboring opposite signs until only $k$ positive legs are left, as in the argument of \cite{uniform}. Every block still has even size. The heights of $2$ visits to one block are different, so $m>0$.

Rotate the positive row by one place. A block meeting the first position has another leg, and the difference of the $2$ heights changes by $k$ up to the choice of order. Both differences are divisible by $m$. Hence $m\mid k$. Each residue now has $k/m$ legs. They are partitioned into even blocks, so $k/m$ is even. For $k=2m$ there are just $2$ legs per residue, and these must be paired.
\end{proof}

The pairing $\rho_m$ is particularly useful. Its first half consists of $m$ different letters, repeated in exactly the same order in the second half. We can therefore regard the whole row as the ordinary pair on a space of dimension $N^m$.

\begin{lem}\label{real}
A biunitary matrix $u$ fixes $\rho_m$ on $2m$ positive legs if and only if every ordered product of $m$ coordinates of $u$ is self-adjoint, repetitions allowed.
\end{lem}
\begin{proof}
Put $W=u^{\otimes m}$. The partition vector is $\sum_I e_I\otimes e_I$, with $I$ running over multi-indices of length $m$. Its equation is $WW^t=1$. Since $W$ is unitary this is equivalent to $W^t=W^*$, as claimed.
\end{proof}

We now construct the families of interest. Write $P_{even}$ for the category of all uncolored partitions with even block sizes, and $NC_{even}$ for its noncrossing part. The categories of $H_N$ and $H_N^+$ are $P_{even}$ and $NC_{even}$ respectively, see \cite{bs,weber}. For a partition with constant height modulo $m$ on each block let $\pi_r$ be the uncolored restriction to the legs at residue $r$, in their original order. Empty restrictions are allowed.

\begin{defn}\label{lift}
For $m\geq2$ and $NC_{even}\subset\mathcal D\subset P_{even}$ an uncolored category, let $\mathcal C_m(\mathcal D)$ consist of the signed rows $\pi$ such that
\[
 c(\pi)\in 2m\mathbb Z,\qquad
 h\ \text{is constant modulo }m\text{ on each block},\qquad
 \pi_r\in\mathcal D\quad(0\leq r<m),
\]
where $h$ denotes the lower height of a step. We call this the cyclic lift of $\mathcal D$.
\end{defn}

For example, $\rho_m$ is always present, because every restriction is a pair. The alternating block of size $4$ is present too, because all its legs have height zero.

Let us go back to the word $+,+,-,+,+,+,+,+$ in the introduction, with $m=3$. The lists of positions at the $3$ residues are
\[
 (1,6),\qquad (2,3,4,7),\qquad (5,8).
\]
There is no choice on the first and last lists. Write $a,b$ for the corresponding pairs. On the middle list we can put a $4$-block or either of the $2$ noncrossing pairings. This gives
\[
 acccbacb,\qquad accdbadb,\qquad acddbacb .
\]
The only further possibility is $acdcbadb$, and this occurs precisely when the crossing belongs to $\mathcal D$. Notice that the pairs $a,b$ already cross when we start with $NC_{even}$. It is the crossing within a single list that matters.

It is useful here to see what the cyclic order does to the heights. For example take $m=3$ and rotate the first positive leg of our word to the end. The row of heights changes as follows.
\[
 \renewcommand{\arraystretch}{1.2}
\begin{array}{|c|rrrrrrrr|}
 \hline
 \text{before}&0&1&1&1&2&3&4&5\\ \hline
 \text{after}&0&0&0&1&2&3&4&5\\ \hline
\end{array}
\]
The old first leg is now at height $5$. Modulo $3$ the old lists numbered $0,1,2$ become the new lists numbered $2,0,1$ respectively, with a rotation of the first list. This explains the choice of the lower end also for the negative steps.

\begin{prop}\label{exists}
The cyclic lift is a category, giving an easy liberation of $\mathbb Z_{2m}H_N$ with support period exactly $m$.
\end{prop}
\begin{proof}
Tensoring concatenates the restrictions at each residue. A cyclic change of the starting point translates the residues and cyclically rotates some restrictions, since the total charge is zero modulo $m$. Reversing the row and inverting signs reverses the path, up to translation. Any $2$ adjacent opposite steps traverse the same edge. Contracting them acts by an ordinary contraction on one restriction and leaves the others unchanged. The duality pairs are present, proving the category assertion.

The alternating $4$-block makes the coordinates partial isometries, so a classical matrix is monomial. Since all permutation matrices belong, it suffices to test $diag(t_1,\ldots,t_N)$. The pairing $\rho_m$ requires
\[
 (t_{i_1}\ldots t_{i_m})^2=1
\]
for arbitrary indices. Taking them all equal gives $t_i^{2m}=1$, and changing one gives $t_i^2=t_j^2$. Conversely a common $2m$-th root times independent signs fixes all our rows, by total charge and even block sizes.

The support period divides $m$ by Proposition~\ref{forced}. To check equality, on the standard basis of $\mathbb C^m$ take the cyclic shift $z$ and the projection $e$ onto the first basis vector. In dimension $N=2$ put
\[
 p=\begin{pmatrix}e&1-e\\1-e&e\end{pmatrix},\qquad u_{ij}=p_{ij}z .
\]
This is biunitary since $p$ is magic and $z$ is unitary. In a product of its coordinates with prescribed signs one obtains, in order, the factors
\[
 z^{h_t}p_{i_tj_t}z^{-h_t}
\]
followed by $z^{c(\pi)}=1$. The factors are diagonal, and on a block they use the same conjugation. Summing over the common input on that block gives one for constant outputs and zero otherwise. Thus the model satisfies all fixed vector equations. Its row sums are $z$, with $z^l e z^{-l}=e$ precisely for $m\mid l$. This proves equality.
\end{proof}

The shift model sees the difference between the $2$ supports already on the first entry. In the notation of the proof we have
\[
 u_{11}u_{11}^*=e,\qquad u_{11}^*u_{11}=z^{-1}ez.
\]
These $2$ projections are orthogonal. More generally the first $m$ translates of $e$ are the $m$ diagonal matrix units. We can take a product of length $l$ starting with $ez$ and continue with $(1-e)z$ at every step up to and including $l=m$. We obtain
\[
 (ez)((1-e)z)^{l-1}=ez^l,\qquad 1\leq l\leq m .
\]
This product is nonnormal until the last step, where we get the projection $e$. We will come back to this phenomenon in Section~\ref{sec5}.

\section{Separating the residues}\label{sec3}

The problem is now to go from a given family to a single orthogonal category. For the categories of pairings of Mang and Weber \cite{mw1,mw2}, the transport argument of \cite{continuous} separates the visits to a given residue. For arbitrary block sizes we can do this directly with the coordinates. We start with the following observation about the pairing $\rho_m$.

\begin{lem}\label{separate}
Suppose that $u$ is biunitary with partial isometries as coordinates and fixes $\rho_m$ on positive legs. Put $z=\sum_j u_{1j}$ and
\[
 c=z^m,\qquad x_{ij}=u_{ij}z^{-1},\qquad y_{ij}=x_{ij}c=u_{ij}z^{m-1}.
\]
Then $z^{2m}=1$, and $y$ is an orthogonal matrix of partial isometries. With $x^{(r)}_{ij}=z^r x_{ij}z^{-r}$ we have
\[
 x^{(r+m)}_{ij}=(x^{(r)}_{ij})^*
\]
for every integer $r$. The algebras generated by the coordinates of $x^{(r)}$ and $x^{(s)}$ commute whenever $r\ne s$ modulo $m$.
\end{lem}
\begin{proof}
The row sum $z$ is unitary. By Lemma~\ref{real} a product of length $m$ stays self-adjoint when any of its factors are replaced by $z$, by expanding the sums. In particular $c=c^*$, so $c^2=1$. The coordinates of $y$ are self-adjoint by the same argument. Right multiplication by the unitary $z^{m-1}$ preserves both unitarity of the matrix and the partial isometry relation on its coordinates. This proves the assertion about $y$.

Since $x_{ij}c=cx_{ij}^*$ we have $cx_{ij}c=x_{ij}^*$. Conjugate by $z^r$ to obtain the shift formula. Now for $0\leq r<s<m$ the product
\[
 x^{(r)}_{ij}x^{(s)}_{kl}c
 =z^r u_{ij}z^{s-r-1}u_{kl}z^{m-s-1}
\]
is again self-adjoint. Taking its adjoint and moving $c$ to the right gives $x^{(s)}_{kl}x^{(r)}_{ij}c$. This proves commutation.

Translating the window of $m$ positions by conjugation gives commutation for every $r<s<r+m$. In that case $s<r+m<s+m$, so we can use the same result for $s,r+m$. This gives commutation with the adjoint, and proves the assertion about the algebras.
\end{proof}

To see what can go wrong with commutation after multiplying by $c$, let $m=2$. Take the group of $2$ commuting generators $a,b$ of infinite order, freely generating $\mathbb Z^2$, and form the semidirect product by the rotation of order $4$ given by
\[
 zaz^{-1}=b,\qquad zbz^{-1}=a^{-1}.
\]
Inside its group algebra take the diagonal matrix
\[
 u=\begin{pmatrix}z&0\\0&az\end{pmatrix}.
\]
It is biunitary with partial isometries as entries. The nonzero products of length $2$ are
\[
 z^2,\qquad bz^2,\qquad az^2,\qquad abz^2 .
\]
They are all self-adjoint since conjugation by $z^2$ inverts the elements of $\mathbb Z^2$. Thus $\rho_2$ is fixed. With $c=z^2$ the matrices in Lemma~\ref{separate} become
\[
 x=\begin{pmatrix}1&0\\0&a\end{pmatrix},\qquad
 x^{(1)}=\begin{pmatrix}1&0\\0&b\end{pmatrix},\qquad
 y=\begin{pmatrix}c&0\\0&ac\end{pmatrix},\qquad
 y^{(1)}=\begin{pmatrix}c&0\\0&bc\end{pmatrix}.
\]
The first $2$ matrices have commuting entries, even when taken together. For the last $2$ matrices we have
\[
 y_{11}y^{(1)}_{22}=b^{-1},\qquad y^{(1)}_{22}y_{11}=b .
\]
On the other hand, products of $2$ entries from each of the last $2$ matrices lie in the commutative group algebra of $\mathbb Z^2$. It is precisely such products that will appear in the formula below.

We will use $y$ only as an orthogonal matrix over the given algebra. In particular we need no formula for its coproduct. Write $y^{(r)}=z^r y z^{-r}$ entrywise.

\begin{prop}\label{product}
Let $u,x,y,z$ be as in Lemma~\ref{separate}. On a sign word $\epsilon$ of charge divisible by $2m$ we have
\[
 u_{i_1j_1}^{\epsilon_1}\ldots u_{i_nj_n}^{\epsilon_n}
 =
 \prod_{r=0}^{m-1}
 \left(\prod_{\substack{1\leq t\leq n\\h_t=r\ {\rm mod}\ m}} y^{(r)}_{i_tj_t}\right),
\]
where the factors at each residue are taken in increasing order of the positions. Each residue occurs an even number of times.
\end{prop}
\begin{proof}
Move the powers of $z$ to the right, using $u_{ij}=x_{ij}z$ and $u_{ij}^*=z^{-1}x_{ij}^*$. The final power is one. At height $h_t$ a positive step gives $x^{(h_t)}_{i_tj_t}$ and a negative step gives its adjoint. By Lemma~\ref{separate} we can now group the factors according to the residues of their heights.

Fix $0\leq r<m$. The edges at heights $r+jm$, $j\in\mathbb Z$, cut the integer line into intervals of $m$ vertices. Number the intervals by the function
\[
 b(n)=\left\lfloor\frac{n+m-1-r}{m}\right\rfloor .
\]
Thus $b(0)=0$ and the edge at $r+jm$ goes from interval $j$ to interval $j+1$. Exactly the visits under consideration change the parity of $b$. The number of visits is even since the final point is in $2m\mathbb Z$.

On moving up across this edge we use $x^{(r)}$ for $j$ even and its entrywise adjoint for $j$ odd. On moving down we reverse this rule, but we are then starting in interval $j+1$. Thus in either direction we use $x^{(r)}$ when starting in an even interval and its entrywise adjoint when starting in an odd one. The factors alternate, starting without an adjoint.

Finally each consecutive pair in this list satisfies
\[
 x^{(r)}_{ij}(x^{(r)}_{kl})^*
 =x^{(r)}_{ij}c\,x^{(r)}_{kl}c
 =y^{(r)}_{ij}y^{(r)}_{kl}.
\]
This gives the formula.
\end{proof}

Observe that we moved the $x$'s past one another before introducing $y$. We have proved commutation for the different algebras of $x$'s. The same assertion for the individual $y$'s would need a separate argument, since they all contain the factor $c$.

For example, for the word in the introduction at $m=3$, write $x_j$ for the entry of $x$ selected at position $j$, and use the same convention for $y_j$. After grouping by residues we get
\[
 (x_1 x_6^*)
 \big(x_2^{(1)}(x_3^{(1)})^* x_4^{(1)}(x_7^{(1)})^*\big)
 \big(x_5^{(2)}(x_8^{(2)})^*\big).
\]
Here the adjoints at $6,7,8$ come from the second turn around the cycle. The one at $3$ comes from the negative sign. Pairing successive factors within each parenthesis gives
\[
 (y_1 y_6)
 \big(y_2^{(1)}y_3^{(1)}y_4^{(1)}y_7^{(1)}\big)
 \big(y_5^{(2)}y_8^{(2)}\big).
\]
Thus we can recover the same $3$ lists from the product itself.

We come to the main point. Even after separating the product, we have to know that an equation involving all residues together implies each of the individual equations. Here the partial isometries come into play.

\begin{thm}\label{split}
Under the assumptions of Lemma~\ref{separate}, let $\pi$ be a signed partition of charge divisible by $2m$ whose blocks have constant height modulo $m$. Then
\[
 u^\epsilon\xi_\pi=\xi_\pi
 \quad\Longleftrightarrow\quad
 y^{\otimes n_r}\xi_{\pi_r}=\xi_{\pi_r}\quad(0\leq r<m),
\]
where $n_r$ is the number of legs at residue $r$ and the restrictions are uncolored.
\end{thm}
\begin{proof}
For a matrix $w$ and an uncolored partition $\sigma$ on $l$ legs put
\[
 F_\sigma(w;i)=\sum_{j:\,\sigma\leq\ker j}w_{i_1j_1}\ldots w_{i_lj_l},
 \qquad \delta_\sigma(i)=
 \begin{cases}1&\sigma\leq\ker i,\\0&\text{otherwise}.\end{cases}
\]
Use the value one for both expressions on the empty row. Write $i(r)$ for the restriction of $i$ to the visits at $r$. Since no block uses $2$ residues, the sums over inputs at different residues are independent. Proposition~\ref{product} turns the equation on the left into
\[
 \prod_{r=0}^{m-1} F_{\pi_r}(y^{(r)};i(r))=
 \prod_{r=0}^{m-1}\delta_{\pi_r}(i(r))
\]
for all outputs. The individual equations imply this one by conjugation.

Conversely, for any orthogonal matrix $w$ of partial isometries, any row index $a$ and any partition $\sigma$ on $2l>0$ legs we have
\[
 F_\sigma(w;a,\ldots,a)=\sum_j w_{aj}^{2l}=\sum_j w_{aj}^2=1 .
\]
Indeed the squares in a row are orthogonal projections. A change of column in a product from that row gives zero, and every constant input is allowed.

Leave the outputs at one residue $r$ arbitrary and take all other outputs equal to $1$. Every other factor on each side becomes one. This gives the equation for $y^{(r)}$ alone, and conjugation by $z^{-r}$ gives the equation for $y$.
\end{proof}

For instance, take the last partition $acdcbadb$ of our example with $m=3$. We can read off the crossing on the middle list by testing the original equation just on the outputs
\[
 (1,i,k,l,1,1,n,1).
\]
The $2$ pairs outside this list each contribute one. After conjugating back we are left with
\[
 \sum_{j,t} y_{ij}y_{kt}y_{lj}y_{nt}=\delta_{il}\delta_{kn}.
\]
This is the ordinary crossing equation for $y$. Bending $2$ legs upstairs says that the flip commutes with $y^{\otimes 2}$, or equivalently that the coordinates of $y$ commute. In the general argument the $2$ outside pairs can be replaced by arbitrarily complicated partitions, with exactly the same effect.

\section{The maximal period case}\label{sec4}

To go back from the $m$ residues to one ordinary partition, we can do something particularly simple. On the alternating word
\[
 +,-,+,-,\ldots,+,-
\]
we keep traversing the edge from $0$ to $1$ in the $2$ directions. All the legs are therefore at residue zero. Write $Alt(\sigma)$ for the partition $\sigma$ on this word, when $\sigma$ has an even number of legs.

\begin{prop}\label{ordinary}
Let $G$ be an easy liberation of $\mathbb Z_{2m}H_N$ with support period $m$, and let $\mathcal C$ be its category. Then
\[
 \mathcal D=\{\sigma\in P_{even}\mid Alt(\sigma)\in\mathcal C\}
\]
is an orthogonal category containing $NC_{even}$.
\end{prop}
\begin{proof}
We have the positive pairing $\rho_m$ by Proposition~\ref{forced}. Form $y$ as in Lemma~\ref{separate} in every dimension. By Theorem~\ref{split} on the alternating word and Lemma~\ref{ind}, membership in $\mathcal D$ means precisely that $\sigma$ has even blocks and is fixed by $y$ in every dimension.

For an orthogonal matrix over a $C^*$-algebra the fixed partitions form an uncolored category. Indeed, the ordinary pair is fixed by orthogonality and its adjoint is an intertwiner by unitarity. Bending legs with these maps identifies fixed vectors with intertwiners between tensor powers. The latter are closed under compositions, tensor products and adjoints, using the given order of multiplication and unitarity. Thus we can also rotate a leg without a color condition. Intersecting these categories over $N$ and with $P_{even}$ gives the assertion about closure.

Finally each single even block is fixed by $y$. In a fixed column a change of row makes the product zero, and at constant output the even powers sum to one. Removing interval blocks successively gives all of $NC_{even}$.
\end{proof}

We can now prove \hyperref[introA]{Theorem A} in the introduction.

\begin{thm}\label{main}
For every $m\geq2$, cyclic lifting gives an order isomorphism from the orthogonal easy families $H_N\subset P_N\subset H_N^+$ onto the easy liberations of $\mathbb Z_{2m}H_N$ with support period $m$. At the category level the correspondence is
\[
 \mathcal D\to\mathcal C_m(\mathcal D),\qquad
 \mathcal C\to\{\sigma\in P_{even}\mid Alt(\sigma)\in\mathcal C\},
\]
with $\mathcal C_m$ given by Definition~\ref{lift}. These operations are inverse to each other.
\end{thm}
\begin{proof}
Proposition~\ref{exists} gives the forward construction. It is injective since $Alt(\sigma)$ reads $\sigma$ at residue zero and the empty partition elsewhere.

Conversely, take $G$ as in the statement and form $\mathcal D$ by Proposition~\ref{ordinary}. For every member $\pi$ of $\mathcal C$ the charge is divisible by $2m$ and the blocks are even, by Proposition~\ref{monomial}. Lemma~\ref{gap} places each block at a single residue. Theorem~\ref{split} now gives the fixed vector equations for all $\pi_r$ on $y$ in every dimension. Thus all $\pi_r$ belong to $\mathcal D$.

For the other inclusion take a signed partition in $\mathcal C_m(\mathcal D)$. Its restrictions are fixed by $y$ in every dimension, so Theorem~\ref{split} gives the fixed vector equation on $u$. By Lemma~\ref{ind} the partition belongs to $\mathcal C$. We have proved equality. Both operations preserve inclusions of categories, and passing to quantum groups reverses inclusions on both sides.
\end{proof}

There is a useful way of writing the answer directly in terms of fixed spaces. Let $w$ be the fundamental matrix of $P_N$, and $u$ that of its cyclic lift. Given the sign word $\epsilon$, let $n_r$ count the visits to residue $r$. Write $T_\epsilon$ for the permutation of tensor factors which puts the $m$ lists of legs back into their original positions. We have
\[
 Fix(u^\epsilon)=
 \begin{cases}
 T_\epsilon\left(\displaystyle\bigotimes_{r=0}^{m-1}Fix(w^{\otimes n_r})\right)
     &\text{if }2m\mid c(\epsilon),\\[5pt]
 0 &\text{otherwise}.
 \end{cases}
\]
Indeed, in the first case we can choose the $m$ uncolored partitions independently. The vector of the resulting partition is the image under $T_\epsilon$ of the tensor product of their vectors. Taking spans gives the formula, even in small dimensions where the partition vectors can be linearly dependent. In the second case the scalar subgroup alone forces the fixed space to vanish.

Let us explain the uncountability assertion in the introduction. In the construction of Raum and Weber \cite{rwg} we can restrict to varieties of groups containing $\mathbb Z_2$. Indeed an identity of such a variety has even exponent sum in each variable. On writing the free generators as $a_1a_j$ with the $a_i$ involutions, every letter therefore occurs an even number of times. Thus the corresponding categories have even blocks.

There are still uncountably many choices. A variety not containing $\mathbb Z_2$ has an identity $x^e=1$ with $e$ odd, by setting all but one variable equal to one in an identity failing on $\mathbb Z_2$. Adjoining $\mathbb Z_2$ to the variety and then imposing $x^e=1$ recovers it, since the square of every original identity still holds in the join. Thus adjoining $\mathbb Z_2$ has at most countable fibers. The assertion follows from \cite{rwg} and Theorem~\ref{main}.

We finish this section by recording the case in which the period need not be prescribed.

\begin{cor}
For $p$ prime the easy liberations of $\mathbb Z_{2p}H_N$ with nonnormal coordinates are exactly the cyclic lifts obtained by taking $m=p$ in Theorem~\ref{main}.
\end{cor}
\begin{proof}
The support period divides $p$ by Proposition~\ref{forced}. Normality is equivalent to period one, so the remaining period is $p$. Apply Theorem~\ref{main}.
\end{proof}

\section{Products of coordinates}\label{sec5}

We now fix a finite even scalar order $k$, write $m$ for the support period of an easy liberation of $\mathbb Z_k H_N$, and put $s=k/m$. By Proposition~\ref{forced} we have an even integer $s\geq2$. We would like to understand the products of $m$ coordinates. For this purpose we need a little more than the commutation of $v_i^m$ with $p_{ij}$.

Fix $i,j$ and put $P_t=v_i^t p_{ij}v_i^{-t}$. We have $P_0=p_{ij}$ and $P_{m-1}=q_{ij}$. The next observation allows us to change the row at each of the intermediate steps.

\begin{lem}\label{transport}
For any coordinate $x$ of $u$ we have
\[
 P_t x=xP_{t-1}
\]
for $1\leq t<m$, with no restriction on the indices of $x$.
\end{lem}
\begin{proof}
Take a row on $k$ positive legs as in Proposition~\ref{forced}. Among the cyclic gaps between successive visits to a block choose one of shortest distance $l$. Thus $l$ is a multiple of $m$. The $l-1$ letters inside the gap are distinct, and each occurs outside the gap too, since every block has even size.

The range argument at the beginning of the proof of Lemma~\ref{gap} gives
\[
 q_{ij}x_1\ldots x_{l-1}=x_1\ldots x_{l-1}p_{ij}
\]
for arbitrary coordinates. Indeed all the interior inputs can be prescribed independently, and the range vanishes at unequal end outputs, regardless of the interior outputs. We may therefore take arbitrary interior outputs as well.

By linearity put $v_i$ everywhere except at place $l-t$, where we put $x$. We obtain
\[
 q_{ij}v_i^{l-1-t}xv_i^{t-1}=v_i^{l-1-t}xv_i^{t-1}p_{ij}.
\]
Cancelling the outside powers and using $P_{t-l}=P_t$ gives the result.
\end{proof}

We apply this to a walk on the cycle of length $m$. Label the edge from $r$ to $r+1$ by $r$ modulo $m$. At $m=2$ the $2$ edges have different labels, even though they have the same endpoints. We call $2$ visits neighbors at a residue when no other visit to that residue occurs between them.

\begin{lem}\label{join}
In any row of the category we can join the blocks of $2$ neighboring visits at a residue, leaving all legs and signs in place. The projection imposing equality of the $2$ indices is itself an intertwiner, given by a balanced partition.
\end{lem}
\begin{proof}
Write the interval as $eXf$, with end signs $e,f$. Delete the common edge of the $2$ end steps from the cycle. This leaves a path, which we number from $0$ at the target of the deleted positive edge to $m-1$ at its source, following the positive direction. The walk $X$ stays in this path. At vertex $h$ use the projection $P_{m-1-h}$. By Lemma~\ref{transport} and its adjoint we have
\[
 P^{-e}_{ij} W=W P^f_{ij}
\]
for every product $W$ along $X$ with the indicated signs. Indeed the starting projection is $q_{ij}$ or $p_{ij}$ according as $e$ is positive or negative, and the final one is $p_{ij}$ or $q_{ij}$ according as $f$ is positive or negative. This includes the path with one vertex.

It follows that $u_{ij}^e W u_{rl}^f$ vanishes if exactly one of $i=r$, $j=l$ holds, by row and column orthogonality of $P^f$. This is precisely commutation with the equality projection on the end positions. On bending the upper legs down we get a balanced partition, with the $2$ ends and their copies in one block. By Lemma~\ref{ind} it belongs to the category. Applying the projection to the given vector joins the $2$ blocks.
\end{proof}

On a positive row we can therefore join all the visits to each residue. Write
\[
 \Omega_{k,m}=(a_1\ldots a_m)^s
\]
for the result, with the $m$ letters distinct. For instance at $k=12$ we obtain $(ab)^6$, $(abc)^4$ and $(abcdef)^2$ at the $3$ possible nonnormal periods.

\begin{thm}\label{length}
The category contains $\Omega_{k,m}$. Every product $w$ of $m$ coordinates is a normal partial isometry satisfying $w^s=ww^*$. Moreover $m$ is the least positive length at which all products are normal partial isometries in every dimension.
\end{thm}
\begin{proof}
The first assertion follows from Lemma~\ref{join}, since all blocks of the positive row are confined to single residues. Use the matrix $W=u^{\otimes m}$. It is biunitary, since its entrywise adjoint is the tensor power of $\bar u$ with the order of the legs reversed. The equation of $\Omega_{k,m}$ is the fixed vector equation of the positive $s$-block for $W$.

Write $w=x_1\ldots x_m$. For the coordinate $x_j$ denote the translates of its range projection by $P^{(j)}_t$ and put $R_j=P^{(j)}_{j-1}$. On moving the range and source projections of $x_j$ to the left and right respectively, Lemma~\ref{transport} gives
\[
 \begin{aligned}
 (x_1\ldots x_{j-1})x_jx_j^*&=R_j(x_1\ldots x_{j-1}),\\
 (x_{j+1}\ldots x_m)^*x_j^*x_j&=R_j(x_{j+1}\ldots x_m)^* .
 \end{aligned}
\]
Indeed we start at $0$ and go up $j-1$ times in the first formula, and start at $m-1$ and go down $m-j$ times in the second. Thus
\[
 ww^*=R_m\ldots R_1,\qquad w^*w=R_1\ldots R_m .
\]
Each successive product $R_j\ldots R_1$ is self-adjoint, being the product of $x_1\ldots x_j$ with its adjoint. It is a projection by induction, since $R_j$ then commutes with the preceding projection. The $2$ displayed products are adjoints of one another and hence equal.

At constant output the $s$-block equation says that the sum of the $s$-th powers in a row of $W$ is one. Multiplying by the range projection of a given entry gives the desired relation, by orthogonality in that row.

Finally suppose all entries of $u^{\otimes r}$ are normal partial isometries. In the row $(i,\ldots,i)$ their sum $v_i^r$ commutes with all their range projections by orthogonality. Summing these projections over columns beginning with $j$ gives $p_{ij}$ by unitarity, starting at the last factor. Thus $m\mid r$, proving minimality.
\end{proof}

For the converse interpretation of the power relation, a biunitary matrix of normal partial isometries satisfying $w^s=ww^*$ on its entries fixes the positive $s$-block. Indeed in one column a change of row makes the product vanish, and at constant output the powers sum to one. This proves \hyperref[introB]{Theorem B} and identifies the precise partition which replaces $\rho_m$.

In the notation of \cite{bessel,bv} the universal group for these relations on a matrix of size $N^m$ is
\[
 H_{N^m}^{s+}=\mathbb Z_s\wr_* S_{N^m}^+,
\]
with $\wr_*$ the free wreath product of Bichon \cite{bichon}. The entries of $u^{\otimes m}$ can of course satisfy further relations.

There is also a useful test involving only balanced rows. On $m+1$ positive legs take the projection equating the first and last indices. It belongs to the category by Lemma~\ref{join}. Conversely, for a biunitary of partial isometries this projection implies
\[
 q_{ij}v_i^{m-1}=v_i^{m-1}p_{ij}.
\]
Indeed use the vanishing for different end outputs and equal end inputs, as in Lemma~\ref{gap}, and sum over the intermediate columns. Hence this single balanced test forces the period to divide $m$.

\section{Lifting normal families}\label{sec6}

For general $s$ the signs at a residue matter. We write $\pi|_r$ for the restriction of a row to the visits at $r$, keeping the signs. If a walk has charge divisible by $m$, each of its $m$ restrictions has charge $c(\pi)/m$. Indeed the number of positive traversals minus the number of negative traversals is the same at each edge, by conservation at the vertices.

We use the following elementary observation. For a category containing the alternating $4$-block, with even blocks and row charges generating $k\mathbb Z$, the classical version is $\mathbb Z_k H_N$ precisely when the gcd of the block charges is $2$. Indeed, assigning one index to a given block and another index everywhere else tests the ratio of the $2$ diagonal entries to the power given by the block charge. Conversely a common $k$-th root times independent roots of order this gcd satisfies all equations. The gcd divides $k$, and the alternating $4$-block gives monomiality.

\begin{defn}\label{signed}
Fix $k=ms$ with $s$ even. For the category $\mathcal C$ of an easy liberation of $\mathbb Z_k H_N$ of period $m$ put
\[
 R_m(\mathcal C)=\{\pi|_r\mid\pi\in\mathcal C,\ 0\leq r<m\}.
\]
For the category $\mathcal D$ of a normal easy liberation of $\mathbb Z_s H_N$ let $L_m(\mathcal D)$ consist of the rows of charge divisible by $k$, with constant height modulo $m$ on each block and with $\pi|_r\in\mathcal D$ for every $r$.
\end{defn}

At $m=1$ both operations are the identity. At $s=2$ a normal family as above has self-adjoint entries, by Theorem~\ref{length}. Its category is obtained by allowing all signs on an orthogonal category. Thus in this case we recover the construction of Section~\ref{sec2}.

\begin{prop}\label{restrict}
The rows $R_m(\mathcal C)$ form the category of a normal easy liberation of $\mathbb Z_s H_N$.
\end{prop}
\begin{proof}
Suppose $m\geq2$. We can realize any given restriction at edge zero. Indeed go from vertex zero to a suitable starting vertex in the path obtained by deleting edge zero, insert the given row there, then retrace the path with nested dual pairs. The inserted row is closed modulo $m$, so the added legs avoid edge zero. This operation is allowed by rotation and tensoring with dual pairs.

We can now concatenate any $2$ restrictions. Rotation to a chosen visit rotates the restriction, with a possible change of the name of its edge. Reversing the path and changing signs gives the adjoint. For contraction of neighboring opposite signs on a restriction, the intervening walk avoids the given edge and returns to the same vertex. It is a closed walk on a path, so we can remove it by successive contractions of adjacent opposite steps. No block of the chosen residue is touched. Contract the $2$ indicated signs to finish.

We have the dual pairs and the alternating $4$-block. The row charges give $s\mathbb Z$, and all block charges are retained, so their gcd is $2$. Finally $\Omega_{k,m}$ gives the positive $s$-block. Adjacent visits give normality by Lemma~\ref{gap}.
\end{proof}

In the other direction the construction allows us to choose the restrictions independently once the original signs have been specified.

For instance, take $m=3$ and the word with signs $+,+,-,+$ prescribed at residue zero. With $s=2$ this is a possible word. In order to go from the end of the first step to the beginning of the second, we traverse edges $1,2$. We can then take the last $2$ prescribed steps and use the same path to close up. Thus we get
\[
 \renewcommand{\arraystretch}{1.2}
\begin{array}{|c|rrrrrrrr|}
 \hline
 \text{sign}&+&+&+&+&-&+&+&+\\ \hline
 \text{residue}&0&1&2&0&0&0&1&2\\ \hline
\end{array}
\]
and there are $2$ positive legs at each of the other residues. This time we have constructed the original word starting with one of its restrictions.

\begin{thm}\label{adjunction}
The category $L_m(\mathcal D)$ gives an easy liberation of $\mathbb Z_k H_N$ of period $m$. We have
\[
 R_m L_m(\mathcal D)=\mathcal D,\qquad
 \mathcal C\subset L_m(\mathcal D)\ \Longleftrightarrow\
 R_m(\mathcal C)\subset\mathcal D .
\]
In particular every divisor of $k/2$ occurs as a support period.
\end{thm}
\begin{proof}
The category operations act on the signed restrictions as in Proposition~\ref{exists}, now retaining signs. To realize a row of $\mathcal D$ at edge zero, use the path with this edge deleted to go from vertex zero to the starting point of the first prescribed step, then from the end of each step to the beginning of the next. At the end return to vertex zero in the same path.

The other edges have sign words of the same charge as the prescribed one. Every word of charge in $s\mathbb Z$ carries a partition of $\mathcal D$. Indeed cancel adjacent opposite signs, fill the remaining word by positive or negative $s$-blocks, and reinsert the dual pairs. The positive $s$-block belongs to $\mathcal D$ by Theorem~\ref{length} at period one. Thus our construction gives the first equality, and the equivalence follows from the definition.

The lifted category contains the alternating $4$-block and $\Omega_{k,m}$. Its row charges give $k\mathbb Z$ and its block charges have gcd $2$ by the first equality. The period divides $m$ by the positive row, and is a multiple of $m$ by the shift model of Proposition~\ref{exists}. For existence one can take the classical group $\mathbb Z_s H_N$ itself, whose category is given by even blocks and total charge divisible by $s$.
\end{proof}

For a fixed normal family the correspondence takes a particularly simple form on fixed spaces. Denote by $w$ the fundamental matrix of the normal family and by $u$ that of its lift. Write $\epsilon|_r$ for the signs at residue $r$. With the permutation $T_\epsilon$ of Section~\ref{sec4} we obtain
\[
 Fix(u^\epsilon)=
 \begin{cases}
 T_\epsilon\left(\displaystyle\bigotimes_{r=0}^{m-1} Fix(w^{\epsilon|_r})\right)
     &\text{if }k\mid c(\epsilon),\\[5pt]
 0 &\text{otherwise}.
 \end{cases}
\]
Indeed the vector of a partition in the lift is obtained by interlacing the vectors of its signed restrictions, and every such choice is available. For a general $\mathcal C$ the same argument with $\mathcal D=R_m(\mathcal C)$ gives an inclusion into the displayed space. Let us see why this can be strict.

For the first composite case take the positive row $abcbabcb$. The letter $b$ gives period dividing $2$, and the $2$ other letters give block charge $2$. Consider also the following row $\tau$.
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{|c|rrrrrrrr|}
 \hline
 \text{sign}&+&+&-&-&+&+&-&-\\ \hline
 \text{letter}&a&b&c&a&d&c&b&d\\ \hline
 \text{height}&0&1&1&0&0&1&1&0\\ \hline
\end{array}
\]
Its restrictions are $aadd$ and $bccb$, both noncrossing pairings of opposite signs. Hence it belongs to every $L_m(\mathcal D)$ for $m\geq2$.

Let $X,Z$ denote the $2$ matrices
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
For $z=(X+Z)/\sqrt2$ we have $z^2=1$ and $zZz=X$. The diagonal matrix $u=diag(z,Zz)$ fixes $abcbabcb$. Indeed the products at the $2$ residues use $Z$ and $X$ after moving $z$ to the right, and
\[
 (Z^i X^j Z^l X^j)^2=1
\]
for $i,j,l\in\{0,1\}$. But taking the second index on $a,b$ and the first on $c,d$ in $\tau$ gives $ZXZX=-1$. Thus independent choices at the $2$ residues already fail for $k=8$.

\begin{thm}\label{strict}
For every $m\mid k/2$ with $1<m<k/2$ there is an easy liberation of $\mathbb Z_k H_N$ of period $m$ whose category satisfies
\[
 \mathcal C\ \subsetneq\ L_m R_m(\mathcal C).
\]
In fact the row $\tau$ above can always be used to distinguish the $2$ categories.
\end{thm}
\begin{proof}
Write $k=2mn$ and $D=mn$, so $n\geq2$. Generate $\mathcal C$ by the alternating $4$-block and the positive row
\[
 (a_0 B a_1 B\ldots a_{n-1} B)^2,\qquad B=b_1\ldots b_{m-1},
\]
where the $a$'s and $b$'s are distinct. These equations give precisely the indicated classical version by the block charges and the total charge. The visits to $b_1$ give period dividing $m$, and the shift model gives equality.

On $(\mathbb C^2)^{\otimes D}$ number the factors modulo $D$. Let $z$ shift the factors forward by one, and let $A_r$ act by $X$ at $r$, by $Z$ at the positions
\[
 r+h,\qquad h\in\{1,m-1\},
\]
and by the identity elsewhere. At $m=2$ we use just one $Z$. We have $A_r^2=1$, $z^D=1$ and $zA_rz^{-1}=A_{r+1}$. The matrices $A_r,A_s$ anticommute precisely when $r-s$ is one of $\pm1,\pm(m-1)$ modulo $D$. They commute otherwise.

Use $u=diag(z,A_0z)$. A diagonal assignment in the first half of the positive row gives a product of the $A_r$ in increasing order, since the final $z^D$ disappears. At residue zero we select an arbitrary subset of positions. At every other residue we select all positions or none, by the repeated letter $b_j$.

The square of this product is $(-1)^e$, where $e$ counts the selected anticommuting pairs. No such pair occurs inside one residue. Between any $2$ residues with such pairs each position has exactly $2$ neighbors in the other residue. Indeed for $m>2$ the forward residue uses offsets $1,1-m$ and the backward one uses $-1,m-1$. For $m=2$ the offsets are $1,-1$. Since at least one of the $2$ residues is selected in full or omitted, the count is even. This proves the positive row equation, and the alternating $4$-block holds by unitarity of the diagonal entries.

Finally the same assignment in $\tau$ as above gives $A_0 A_1 A_0 A_1=-1$. This excludes $\tau$ from $\mathcal C$, whereas its restrictions put it in $L_m R_m(\mathcal C)$.
\end{proof}

We can locate all these examples in a single interval of categories. For fixed $k,m$ write $\mathcal P$ for all signed rows of even blocks with charge divisible by $k$ and constant height modulo $m$ on each block. This is the lift of the category of the classical group $\mathbb Z_s H_N$.

\begin{prop}\label{interval}
The categories at scalar order $k$, classical version $\mathbb Z_k H_N$ and period $m$ are exactly those satisfying
\[
 \langle\text{alternating }4\text{-block},\,\Omega_{k,m}\rangle
 \ \subset\ \mathcal C\ \subset\ \mathcal P
\]
for which the gcd of the block charges is $2$.
\end{prop}
\begin{proof}
Necessity follows from Sections~\ref{sec1} and \ref{sec5}. Conversely the lower bound gives partial isometries, a row of charge $k$ and a gap of distance $m$. The upper bound forces all row charges to lie in $k\mathbb Z$ and supplies the shift model of period $m$. The block charge condition now gives the classical version.
\end{proof}

The lower bound explains the last condition. On the diagonal, $\Omega_{k,m}$ alone asks for $(t_{i_1}\ldots t_{i_m})^s=1$ for every choice of indices. Taking all indices equal and then changing one shows that the solutions are a common $k$-th root times independent $s$-th roots. Thus for $s>2$ the lower bound itself has a larger classical version.

\section{Balancing the blocks}\label{sec7}

We have seen that in general we must keep some information about the way the residues occur together. We will use the balanced part of the category, together with the relations on the diagonal. The point is to recover the equations involving supports, even when the original partition has blocks of nonzero charge.

Write $\mathcal B$ for the partitions in $\mathcal C$ having charge zero on each block. This is the intersection with the category of $K_N$. It contains the alternating $4$-block, so it gives an easy liberation $L$ of $K_N$. Its support period is $m$. Indeed $G_N\subset L_N$ gives one divisibility, and the balanced test at the end of Section~\ref{sec5} gives the other.

We recall the fixed vector criterion of \cite{full}. Use one letter per block, writing $a^e$ at a visit to $a$ of sign $e$. On assigning a row $i_a$ to each letter, let $v_X$ be the word $X$ evaluated on the row sums. Repeated row indices are allowed. For an arc $a^e X b^f$ put
\[
 \Delta=a^{\delta(-e)} X b^{-\delta(f)},\qquad
 \delta(+)=0,\quad\delta(-)=1 .
\]
This is the word between the lower ends of the $2$ indicated steps. To see the effect of the signs, we have
\[
 \renewcommand{\arraystretch}{1.2}
 \begin{array}{|c|c|c|c|c|}
 \hline
 (e,f)&(+,+)&(+,-)&(-,+)&(-,-)\\ \hline
 \Delta&aX&aXb^{-1}&X&Xb^{-1}\\ \hline
 \end{array}
\]
and so the open string $X$ alone suffices when we arrive at the first lower end and leave from the second. A gap is an arc between successive visits to one block, in cyclic order. The blocks $a,b$ cross if their visits include $a,b,a,b$ in cyclic order.

\begin{prop}\label{tests}
For a biunitary matrix of partial isometries a row $\pi$ is fixed precisely when the following conditions hold for all assignments and columns.
\begin{enumerate}
\item We have $v_\pi=1$.
\item For every gap at $a$ we have $[p_{i_a j},v_\Delta]=0$.
\item For crossing blocks $a,b$ we have $[p_{i_a j},v_\Delta p_{i_b l} v_\Delta^*]=0$ for an arc from $a$ to $b$.
\end{enumerate}
In the last test any one arc for the given pair suffices.
\end{prop}
\begin{proof}
Here are the details concerning the charges. In Lemma~\ref{gap} take outputs constant on blocks of the middle interval, allowing a different output on each block. The range argument and the summation in order of increasing gap length are unchanged. The same summation works when we prescribe an input at one chosen visit to each of any number of through blocks. Indeed a prescribed position lying inside a shorter gap still belongs to a through block of that gap.

Applying the summation to a whole fixed row gives the first test. In the local identity $P^{-e}_{i_a j}W_X=W_X P^f_{i_a j}$ at a gap, summing over all through inputs gives the second. Retaining one input $l$ at a through letter $b$ in $X=Yb^h Z$ gives
\[
 W_X=v_Y P^h_{i_b l}v_Y^* v_X
\]
after the other inputs are summed. Cancelling $v_X$ by the second test gives the third. The first $2$ tests identify the projections transported to the beginning of the row at all visits to one block, by multiplying the successive gap identities. Changing the cut conjugates them all by one unitary. This proves independence of the arc.

Conversely, establish the local identities by induction on the gap length. All the shorter identities allow the summation inside $X$, retaining one input on each through block. This gives the ordered product of the displayed conjugated projections, one for each such prescription, followed by $v_X$. Each projection commutes with $P^{-e}_{i_a j}$ by the third test, since its block crosses $a$. The second test handles $v_X$, including the empty gap. Summing on the whole row now gives one at all outputs constant on blocks. These coefficients account for the entire squared norm of the partition vector, so all others vanish by unitarity.
\end{proof}

Our aim is to obtain the last $2$ tests from balanced partitions. We make use of a simple feature of the first test. If a letter occurs only inside a given interval $X$, we can change its row index without changing $v_X$. Indeed all factors outside $X$ are unchanged and invertible, and both full readings are one. This works in particular for identifying such a letter with another letter.

\begin{lem}\label{prepare}
Consider in a row of $\mathcal C$ an interval $a^e X b^f$, where $X$ contains neither end letter, and $a=b$ is allowed. By joins in $\mathcal C$ we can arrange the following properties.
\begin{enumerate}
\item The end letters are retained and only letters internal to $X$ are renamed.
\item At each residue all letters in $X$ now meet the complement of $X$, with one possible exception. In this exceptional case all visits in $X$ at the residue belong to a single internal block, and neither end uses this residue.
\end{enumerate}
The word $v_X$ is unchanged whenever the full readings of the original row are one for all assignments.
\end{lem}
\begin{proof}
At a given residue keep all the letters of $X$ occurring outside $X$ and any end letters at this residue. If there is a kept letter, join a neighboring internal letter to a kept one by Lemma~\ref{join}. Repeat until no internal letter remains. If there is no kept letter, join all visits of $X$ at this residue into one block. The observation about the first test proves the last assertion.
\end{proof}

Recall also the doubling operation. On keeping an interval $J$ and composing with the adjoint, we get $JJ^*$, where the star reverses the order and inverts signs. A block meeting the complement has the same name on both sides. A block internal to $J$ has $2$ different names, one per copy. It is the latter convention that can prevent the result from being balanced.

In doubling an interval starting at the displayed $a^e$, the copies of an exceptional block can be joined across the first seam whenever $X$ follows this $a^e$. Indeed the first visit in $X$ and its mirror are neighbors at their residue, since $a$ uses a different one.

\begin{prop}\label{gapbalanced}
Suppose a biunitary matrix of partial isometries fixes $\mathcal B$ and satisfies the first test for $\mathcal C$. Then it satisfies the gap test for $\mathcal C$.
\end{prop}
\begin{proof}
For a gap $a^e X a^f$ apply Lemma~\ref{prepare} and double the resulting closed interval. Join the copies of $a$ at a seam if necessary. Join also the $2$ copies of each exceptional block as above. Every letter is now shared with its mirror, so the resulting row belongs to $\mathcal B$.

Since Lemma~\ref{prepare} can join internal letters of $X$ to $a$, the $2$ displayed visits to $a$ need no longer be successive. The gap tests of this balanced row identify the transported projections at those visits nonetheless. The intervening word has the same value as before, giving the original gap test.
\end{proof}

For instance consider the positive row $abcbadcd$ in the upper category $\mathcal P$ of Section~\ref{sec6} at $k=8$, $m=2$. In the gap $bcb$ at $a$, the letter $c$ is through and $b$ is exceptional. Doubling the interval $abcba$ and joining the copies of $a$ gives
\[
 a b c b a\, a^{-1} (b')^{-1} c^{-1} (b')^{-1} a^{-1}.
\]
The gap across $a a^{-1}$ from $b$ to $(b')^{-1}$ uses no other visit to their residue. Thus we can identify $b,b'$. Only after this operation is the row balanced. It gives the original commutation with $v_a v_b v_c v_b$, where we have used the letters themselves as row indices.

For the crossing test we have to do the doubling twice. There is a simplification here. A block already balanced inside the interval of the second doubling can safely split into $2$ copies.

\begin{prop}\label{crossbalanced}
Under the assumptions of Proposition~\ref{gapbalanced} the crossing tests of $\mathcal C$ hold as well.
\end{prop}
\begin{proof}
Take a gap at $a$ with $b$ through and stop at the first $b$ inside the gap. This gives a cyclic reading
\[
 a^e X b^f Y a^h Z
\]
where $Z$ contains a $b$ and $X$ contains neither $a$ nor $b$. Apply Lemma~\ref{prepare} to $a^e X b^f$, keeping the notation $X,Y,Z$ for the resulting strings. The word on the chosen arc has the same value as before. In particular the indicated $b$ still meets $Z$.

Double $a^e X b^f Y a^h$. Join the copies of $a$ at a seam if necessary, and join the copies of the exceptional blocks across the seam at $a^e$. The result reads cyclically
\[
 b^{-f} X_2^*\, a^{-e}a^e\, X_1 b^f\,
 Y_1\, a^h a^{-h}\,Y_2^* ,
\]
where the subscripts allow for the different names of the $2$ copies. In particular both displayed $b$'s have the same name since $b$ meets $Z$.

Now double the interval from the displayed $b^{-f}$ to the displayed $b^f$ through $a^{-e}a^e$. Join the copies of $b$ at a seam if needed. The letter $a$ goes through, by the other seam $a^h a^{-h}$. Consider any letter of $X$ different from $a,b$.
\begin{enumerate}
\item If it meets $Y$, each of its copies goes through in the second doubling.
\item Otherwise it meets $Z$ or was exceptional. In both cases its copies have the same name in $X_2^*,X_1$, and their charges cancel inside the interval being doubled.
\end{enumerate}
Thus the final row is balanced. It contains crossing blocks $a,b$, since the $2$ copies of the middle pair at $a$ alternate with the seams at $b$. The arc $a^e X_1 b^f$ is still present. Its test gives the desired commutation for the original row, by the last assertion of Lemma~\ref{prepare}. Proposition~\ref{gapbalanced} and the independence of the arc finish the proof.
\end{proof}

For instance, take $abcabc$ at $m=3$ and follow the crossing of $a,c$. We first double $abca$, then rotate to start at $c^{-1}$ and double the first $6$ legs. The lines below the rows indicate the intervals being doubled.
\begin{center}
\begin{tikzpicture}[x=7.6mm,y=6mm,font=\small]
 \begin{scope}[shift={(0,0)}]
 \node[anchor=east] at (-1,.35) {Original row};
 \draw[blueink,strand] (0,0) -- (0,1.35) -- (3,1.35) -- (3,0);
 \draw[greenink,strand] (1,0) -- (1,.95) -- (4,.95) -- (4,0);
 \draw[redink,strand] (2,0) -- (2,.55) -- (5,.55) -- (5,0);
 \foreach \i/\a/\col in {0/a/blueink,1/b/greenink,2/c/redink,3/a/blueink,4/b/greenink,5/c/redink}{
  \fill[\col] (\i,0) circle (1.7pt);
  \node[below] at (\i,0) {$\a$};}
 \draw[black!65] (0,-1) -- (3,-1);
 \end{scope}
 \begin{scope}[shift={(0,-3.45)}]
 \node[anchor=east] at (-1,.35) {First doubling};
 \draw[blueink,strand] (2,0) -- (2,1.35) -- (7,1.35) -- (7,0)
 (3,0) -- (3,1.35) (6,0) -- (6,1.35);
 \draw[redink,strand] (0,0) -- (0,.95) -- (5,.95) -- (5,0);
 \draw[greenink,strand] (1,0) -- (1,.55) -- (4,.55) -- (4,0);
 \foreach \i/\a/\col in {0/c^{-1}/redink,1/b^{-1}/greenink,2/a^{-1}/blueink,3/a/blueink,4/b/greenink,5/c/redink,6/a/blueink,7/a^{-1}/blueink}{
  \fill[\col] (\i,0) circle (1.7pt);
  \node[below] at (\i,0) {$\a$};}
 \draw[black!65] (0,-1) -- (5,-1);
 \end{scope}
 \begin{scope}[shift={(0,-6.9)}]
 \node[anchor=east] at (-1,.35) {Second doubling};
 \draw[redink,strand] (0,0) -- (0,1.35) -- (11,1.35) -- (11,0)
 (5,0) -- (5,1.35) (6,0) -- (6,1.35);
 \draw[blueink,strand] (2,0) -- (2,.95) -- (9,.95) -- (9,0)
 (3,0) -- (3,.95) (8,0) -- (8,.95);
 \draw[greenink,strand] (1,0) -- (1,.55) -- (4,.55) -- (4,0)
 (7,0) -- (7,.55) -- (10,.55) -- (10,0);
 \foreach \i/\a/\col in {0/c^{-1}/redink,1/b^{-1}/greenink,2/a^{-1}/blueink,3/a/blueink,4/b/greenink,5/c/redink,6/c^{-1}/redink,7/{(b')^{-1}}/greenink,8/a^{-1}/blueink,9/a/blueink,10/b'/greenink,11/c/redink}{
  \fill[\col] (\i,0) circle (1.7pt);
  \node[below] at (\i,0) {$\a$};}
 \end{scope}
\end{tikzpicture}
\end{center}
In the first doubling $b$ is shared because it occurs in the complement $bc$. In the second doubling the block of $b$ is internal. It splits into $b,b'$, each of charge zero. The crossing of $a,c$ and the original arc $abc$ are still there.

We can now identify the quotient in \hyperref[introC]{Theorem C}. Here and below a word on the diagonal means a relation in the discrete group with its specified generators.

\begin{thm}\label{reconstruct}
Let $G$ be an easy liberation of $\mathbb Z_k H_N$ with $k$ finite and even. For the family $L$ given by its balanced partitions and the diagonal groups $\Gamma_N$ of $G_N$ we have
\[
 C(G_N)=C(L_N)\big/\langle w(v_1,\ldots,v_N)=1\mid w(g_1,\ldots,g_N)=1\rangle ,
\]
with $v_i$ the row sums for $L_N$.
\end{thm}
\begin{proof}
Setting the off-diagonal entries equal to zero in the fixed vector equations presents $\Gamma_N$ by the full readings of $\mathcal C$ under all assignments. By Proposition~\ref{tests} the very same readings hold on the row sums of $G_N$. Thus there is a map from the indicated quotient onto $C(G_N)$.

In the quotient we have all balanced equations and all the first tests. Propositions~\ref{gapbalanced} and \ref{crossbalanced} give the other $2$ tests. Thus all the original vectors are fixed by Proposition~\ref{tests}, giving the inverse map on generators.
\end{proof}

In particular there is a copy of the full group algebra $C^*(\Gamma_N)$ inside $C(G_N)$. Indeed the first test gives a map $g_i\to v_i$ and the diagonal quotient sends $v_i$ back to $g_i$. Thus on the level of $C^*$-algebras we have
\[
 C^*(\Gamma_N)\ \longrightarrow\ C(G_N)\ \longrightarrow\ C^*(\Gamma_N)
\]
with composition the identity. The marking matters here, since each $v_i$ acts by conjugation on the projections with a specified row index.

\section{Parameters of the families}\label{sec8}

We use the balanced list of \cite{full} and the free group $F$ on countably many letters. Relabelings send letters to letters, allowing repetitions. Consider the following data.
\begin{enumerate}
\item A balanced category $\mathcal B$ of an easy liberation of $K_N$ with support period $m$.
\item A normal subgroup $M\subset F$ stable under relabeling and containing all readings of $\mathcal B$. We require
\[
 \{c(w)\mid w\in M\}=k\mathbb Z,\qquad
 \gcd\{c_a(w)\mid w\in M,\ a\text{ a letter}\}=2 ,
\]
where $c_a$ is the exponent sum at $a$ and $c$ the total exponent sum.
\end{enumerate}
The $2$ numerical conditions record the scalar order and the order of the diagonal ratios. Indeed a full reading uses one exponent sum per block. Identifying letters adds the corresponding exponent sums, and conjugation leaves them unchanged.

For each $a$ generate $H_a$ over $M$ by the gap words of $\mathcal B$ marked at $a$. Let $E_{ab}$ be the union of the double cosets $H_a\Delta H_b$ for crossing arcs in $\mathcal B$ from $a$ to $b$. Use all relabelings, include inverses with reversed ends, and add $H_a$ to $E_{aa}$. We keep both end corrections in $\Delta$.

Call a signed partition allowed if, using distinct letters for its blocks, its word belongs to $M$, its gap words belong to the corresponding $H_a$, and its crossing words belong to the corresponding $E_{ab}$. Denote the set of allowed rows by $\mathcal A$. All these tests persist under relabeling.

\begin{lem}\label{allowed}
Let $L$ be given by $\mathcal B$. In the quotient of $C(L_N)$ by the relations of $M$ on its row sums, the partitions fixed in all dimensions are exactly $\mathcal A$.
\end{lem}
\begin{proof}
Proposition~\ref{tests} applied to $\mathcal B$ gives the indicated presentation by $M,H_a,E_{ab}$. Indeed words stabilizing a row of projections form a subgroup. A comparison of $2$ projections is unchanged by multiplying the arc on the left and right by their respective stabilizers. This proves that the allowed partitions are fixed.

We use the separating representation of \cite{full} with the new $M$. Put $\Gamma=F/M$ and denote images by bars. On a finite set $J$ of letters take the vertices
\[
 (a,g\bar H_a),\qquad a\in J,\quad g\in\Gamma .
\]
Join different vertices $(a,g\bar H_a),(b,h\bar H_b)$ when $g^{-1}h\in\bar E_{ab}$. The graph carries the action of $\Gamma$ by left translation.

Take one involution $s_x$ per vertex with commutation along the edges as sole further relations, and form the semidirect product by $\Gamma$. Thus the involutions generate a graph product of copies of $\mathbb Z_2$. For graph products and partial commutation relations see \cite{cf,sw}. In its group algebra the projections $Q_x=(1+s_x)/2$ are distinct by characters of the involution group. Nonadjacent different vertices give noncommuting projections by sending the other involutions to one. Write $\lambda_g$ for the unitaries implementing translation.

For each $a\in J$ use $2$ rows with common row sum $\lambda_{\bar a}$ and give $p$ the diagonal block
\[
 \begin{pmatrix}Q_x&1-Q_x\\1-Q_x&Q_x\end{pmatrix},
 \qquad x=(a,\bar H_a).
\]
Use zero off these blocks. The matrix $q$ is again magic, with $x$ replaced by $\bar a^{-1}x$. Thus $u_{ij}=p_{ij}v_i$ is biunitary with partial isometries as entries. It satisfies the presentation by construction, since assigning rows amounts to relabeling by their types. Taking the first row of each type detects every failed test on $J$. Indeed a failed gap moves the base vertex and a failed crossing gives different nonadjacent vertices. This proves the converse.
\end{proof}

The test on a partition with $b$ blocks thus involves at most $2b$ rows of a matrix, although the group used to test it can be infinite. Also $\mathcal A$ is a category. The matrices in the quotient and their entrywise adjoints are unitary, so bending legs, taking adjoints, tensoring and composing intertwiners are available even before giving the quotient a coproduct.

\begin{thm}\label{parameters}
For finite even $k$ and $m\mid k/2$, the easy liberations of $\mathbb Z_k H_N$ of period $m$ correspond bijectively to the above couples $(\mathcal B,M)$ satisfying the following $2$ tests.
\begin{enumerate}
\item Every balanced allowed row belongs to $\mathcal B$.
\item The readings of the allowed rows normally generate $M$ with relabelings.
\end{enumerate}
The category is $\mathcal A$ and the marked diagonal groups are $F_N/(F_N\cap M)$, where $F_N$ uses the first $N$ letters of $F$.
\end{thm}
\begin{proof}
Given a family, take its balanced category and normally generate $M$ by all readings with relabelings. These are precisely the diagonal relations. In dimension $N$ their normal closure in $F_N$ is $F_N\cap M$, since we can send all unused letters to the first one. The numerical conditions follow from the classical version. Theorem~\ref{reconstruct} and Lemma~\ref{allowed} identify the original category with $\mathcal A$, giving both tests.

Conversely form the easy family of $\mathcal A$. It contains $\mathcal B$ at the category level, hence has partial isometries as coordinates. By the first test its balanced category is exactly $\mathcal B$. By the second its diagonal relations are exactly $M$. Consequently the gcd of the row charges is $k$ and that of the block charges is $2$, since taking products, conjugates and relabelings preserves divisibility of the exponent sums. The classical version is $\mathbb Z_k H_N$ by Section~\ref{sec6}. Its support period is that of its balanced part by Section~\ref{sec7}, hence $m$. Both parameters have been recovered, as claimed.
\end{proof}

Here is an example showing why the scalar order cannot replace the marked diagonal group. Take $k=4m$. In both categories require total charge divisible by $4m$ and constant height modulo $m$ on each block. For a block at residue $r$ write $A,B$ for its charges at heights $r,r+m$ modulo $2m$. Impose respectively
\[
 \mathcal C_1:\quad A-B\in4\mathbb Z,\qquad
 \mathcal C_2:\quad A,B\in2\mathbb Z
\]
on every block. Both are categories. Indeed changing the cut translates the heights and can exchange the $2$ classes. Reversal with sign inversion also negates the charges. Contraction deletes opposite contributions at one height and adds the charges of the blocks concerned if different.

Both categories contain the alternating $4$-block and $\Omega_{4m,m}$. Hence both have period $m$ by the gap and shift tests. On $4m$ positive legs use a single block at every residue except zero. At zero we can put $aabb$ for $\mathcal C_1$ and $abab$ for $\mathcal C_2$, and each choice fails the other test. In particular both have blocks of charge $2$, hence classical version $\mathbb Z_{4m}H_N$. On a balanced block $B=-A$, so both tests reduce to $A$ even. Thus the balanced categories agree, while the families are different.

We can see the difference already on the diagonal in dimension $2$. Use the generators $z,a_0 z$ with $z$ of order $4m$, acting on an abelian group by $za_jz^{-1}=a_{j+1}$. In the first model use $m$ independent generators of order $4$, extended to all indices by $a_{j+m}=a_j^{-1}$. In the second use $2m$ independent generators of order $2$ with $a_{j+2m}=a_j$. These rules define actions since the shifts have order dividing $4m$.

On moving the powers of $z$ to the right, a block assigned the second generator contributes respectively
\[
 a_r^{A-B},\qquad a_r^A a_{r+m}^B .
\]
Thus each model satisfies the relations of its own category. Assigning the second generator to $a$ alone in the $2$ positive examples gives $a_0^2\ne1$ for $abab$ in the first model and $a_0 a_m\ne1$ for $aabb$ in the second.

There is a further consequence of the proof. Write $H_N^l=\mathbb Z_l^N\rtimes S_N$, with the phases chosen independently. The following extension concerns the reconstruction, and does not require the classification at maximal period in Section~\ref{sec4}.

\begin{cor}\label{other}
Let $2\leq l\mid k$ with $k$ finite. For easy liberations of $\mathbb Z_k H_N^l$ the support period $m$ divides $k/l$. Theorems~\ref{length} and \ref{reconstruct} hold with $s=k/m$, and Theorem~\ref{parameters} holds with the gcd of the individual exponent sums changed from $2$ to $l$.
\end{cor}
\begin{proof}
Independent $l$-th roots force the charge of every block to be divisible by $l$. In particular there are no singletons. With pairs alone we would still have all orthogonal matrices, so a larger block occurs. Doubling as in Proposition~\ref{monomial} gives the alternating $4$-block, also when the larger block has size $3$.

The scalar group gives a positive row on $k$ legs. Every block of this row has size divisible by $l$. The rotation argument of Proposition~\ref{forced} gives $m\mid k$, and the $k/m$ legs at each residue now give $l\mid k/m$. The shortest positive gap still has distinct through letters inside, so Lemmas~\ref{transport} and \ref{join} apply. The proof of Theorem~\ref{length} uses only the positive $s$-block and works for odd $s$ too.

Finally the preparation of an interval and the $2$ doublings use only the joins and the word equations. Thus Section~\ref{sec7} applies without change. In Section~\ref{sec8} the individual exponent sums now have gcd $l$ by the same test on diagonal ratios, giving the result.
\end{proof}

\section{Choosing the subgroups}\label{sec9}

We would like to choose the diagonal group without having to prescribe the whole balanced family. We follow \cite{normal}, taking into account the difference between the $2$ ends of a step. We work throughout Sections~\ref{sec9} and \ref{sec10} at fixed finite scalar order $k$, classical version $\mathbb Z_k H_N^l$ with $l\geq2$ dividing $k$, and support period $m\mid k/l$. The case of Theorem D is $l=2$.

We use the tests of Section~\ref{sec7} for any defining list in $K_N^{++}$. Normally generate $M$ by the full readings, generate $H_a$ over $M$ by the corrected gaps at $a$, and form $E_{ab}$ from the corrected crossing arcs by double cosets, inverses with exchanged ends and inclusion of $H_a$ at equal ends. Use all relabelings. These are exactly the universal tests for the family, by Proposition~\ref{tests} and the separating representation of Lemma~\ref{allowed}. Indeed that representation uses only the $3$ sets with their closure rules, irrespective of how they were generated. In particular
\[
 U=\bigcap_a H_a,\qquad
 w\in U\ \Longleftrightarrow\ w\in H_a\quad(a\text{ absent from }w).
\]
For the last equivalence change the fresh letter $a$ to any desired letter.

For a signed string $w$ let $[w]$ be its reading in $F$. Put $A=aa^{-1}$ and $B=bb^{-1}$, the $2$ legs in each pair belonging to the same block. We use the return and diamond
\[
 T_a(w)=A\,w\,A\,w^*,\qquad
 D_{ab}(w)=A\,w\,B\,w^*\,A\,w\,B\,w^*
\]
where the star reverses order and signs. As usual all occurrences of one name belong to one block. A lift of a spelling is a partition of the indicated signs with the letters assigned to its blocks. Several blocks may bear the same letter. For the marked pairs we require the $2$ copies of $A$ to belong to one block and likewise for $B$.

\begin{lem}\label{markedlifts}
There is a lift in the category of each of the following spellings.
\begin{enumerate}
\item The string $w$ when $[w]\in M$.
\item The return $T_a(w)$ when $[w]\in H_a$.
\item The diamond $D_{ab}(w)$ with distinct marked blocks when $[w]\in E_{ab}$ and $a\ne b$.
\end{enumerate}
\end{lem}
\begin{proof}
We can change a spelling by free cancellation, since the contraction joins blocks with equal labels. We can insert inverse neighbors as a new pair. On a return or diamond make these changes on each copy of the path, leaving the marked pairs untouched. For $M$ use the defining rows, juxtaposition for products, reflection with sign change for inverses and surrounding pairs for conjugation. This proves the first assertion.

For a gap $a^e X a^f$ double the interval, joining the copies of $a$ at a seam if necessary. We have a lift of
\[
 a^{-e}a^e\,X\,a^f a^{-f}\,X^* .
\]
A seam $a^{-1}a$ can be expanded to $a^{-1} A a$ on one block by the alternating $4$-block. Thus on starting at the marked $A$ we get the path $a^{\delta(-e)} X a^{-\delta(f)}$, exactly the corrected gap. For a crossing take $a^e X b^f Y a^h Z$ as in Proposition~\ref{crossbalanced}. Its $2$ doublings, without the preparation of $X$, give the marked diamond with seams $a^{-e}a^e,b^f b^{-f}$, allowing separate names in the copies of $X$. Expanding the negative seams as before gives the corrected arc $a^{\delta(-e)}Xb^{-\delta(f)}$. This one arc suffices since the others differ by stabilizers at the $2$ ends, by the marked prefix comparison of Proposition~\ref{tests}.

To finish, a word in $M$ and its inverse can be inserted on the $2$ sides of a marked pair on a single $4$-block. To multiply returns with paths $v,w$, replace the second marked pair in the first return by $w A w^*$ from the second. This is composition after bending the first pair of the second return upstairs. Inversion exchanges the marked pairs. These operations give the second assertion, including relabelings.

For the third assertion multiply the path of a lifted diamond on the left by $h\in H_a$ and on the right by $g\in H_b$. Use the returns just obtained to replace the $2$ marked pairs at each end by
\[
 A\ \to\ h^* A h,\qquad B\ \to\ g B g^* ,
\]
using a separate copy at each occurrence. Together with exchanging the ends and relabeling this gives all required comparisons. The marks survive since the $2$ end labels are different.
\end{proof}

We next remove the end corrections from the subgroup choice. Let $V,W$ be positive strings of length $m-1$ with mutually distinct fresh letters. For an arc $a^e X b^f$ set $\alpha=\delta(-e)$ and $\beta=\delta(f)$. Then
\[
 \Delta=(aV)^\alpha [V^{-\alpha} X W^\beta](bW)^{-\beta}.
\]
This also holds for a gap, where $b=a$. In this formula $V^{-1}=V^*$, and an exponent zero denotes the empty string.

\begin{lem}\label{padding}
We have $aV\in H_a$ for every choice of the letters of $V$, and
\[
 H_a=\langle U,\,aV\mid V\text{ positive of length }m-1\rangle .
\]
For a gap at $a$, membership of $\Delta$ in $H_a$ is equivalent to membership of $[V^{-\alpha} X W^\beta]$ in $U$ when $V,W$ are fresh.
\end{lem}
\begin{proof}
Use the equality projection at distance $m$ following Theorem~\ref{length}. Its bent row reads $aVaa^{-1}V^*a^{-1}$ and gives $aV$ at the first gap. The displayed factorization now gives the equivalence by the fresh letter test, since $X$ avoids $a$. Every gap generator is accounted for, and $M\subset U$.
\end{proof}

For instance take $m=2$, with fresh letters $p,q$. For an arc $a^+ X b^-$ and a gap $a^+ X a^+$ the factorizations are respectively
\[
 aXb^{-1}=(ap)(p^{-1}Xq)(bq)^{-1},\qquad aX=(ap)(p^{-1}X).
\]
Thus we compare $p^{-1}Xq$ between the $2$ stabilizers in the first case, and test $p^{-1}X$ in $U$ in the second. For a gap $a^+ X a^-$ we still use distinct fresh letters $p,q$. Using the same letter at both ends of $p^{-1}Xq$ would introduce a new internal gap. At $m=1$ the added strings are empty.

Here are the first $2$ choices. An internal gap of a string is taken in linear order, without going around the cut.

For a collection $S$ of strings of charge divisible by $m$ and constant height modulo $m$ on each letter, generate a subgroup $B(S)$ by
\begin{enumerate}
\item the readings of the strings in $S$,
\item the readings $[V^{-\alpha}XW^\beta]$ for all their internal gaps,
\end{enumerate}
with all relabelings in both cases. Put
\[
 H_a(S)=\langle B(S),\,aV\mid V\text{ positive of length }m-1\rangle,\qquad
 U(S)=\bigcap_a H_a(S).
\]
Since $B(S)\subset U(S)$, replacing $B(S)$ by $U(S)$ leaves $H_a(S)$ unchanged.

Given $U=U(S)$ use these $H_a$ and put $N(U)=\bigcap_{g\in F}gUg^{-1}$. Call a string a path if its internal gaps have $\Delta\in H_a$ at their respective letters $a$. Make the list $\mathcal W$ of paths $w$ with
\[
 [w]\in N(U),\qquad c(w)\in k\mathbb Z,\qquad c_a(w)\in l\mathbb Z
\]
for every letter $a$. Here $c_a$ is the exponent sum at $a$.

\begin{thm}\label{subchoices}
The possible subgroups $U,M$ are obtained by the following successive choices.
\begin{enumerate}
\item Take any $U(S)$ for which the gcd's of the total and individual charges on $\mathcal W$ are $k,l$ respectively.
\item Choose a sublist of $\mathcal W$ with these same gcd's and take for $M$ the normal closure of its readings with all relabelings.
\end{enumerate}
Only the resulting subgroups are retained. For each such choice there is a solution with all $E_{ab}=F$.
\end{thm}
\begin{proof}
For a given family take for $S$ all paths with reading in $U$. The charge and height conditions hold since $H_a$ has degrees in $m\mathbb Z$, by assigning all letters to $a$. Lemma~\ref{padding} gives $B(S)\subset U$. Conversely take any word in $U$ and a fresh $a$. In a lift of its return by Lemma~\ref{markedlifts}, give distinct names to distinct blocks. The first path reads in $H_a$ by the gap between the marked pairs and avoids $a$, hence reads in $U$. It is a path since all its internal gaps occur in the lift. Relabeling recovers the given word. This proves $B(S)=U$, and Lemma~\ref{padding} recovers the $H_a$.

The original defining rows are paths with readings in $M\subset N(U)$ and they give the required gcd's. This proves necessity, including the test on the whole list $\mathcal W$.

Conversely all generators of $H_a(S)$ have degree divisible by $m$, by the height condition. The core $N(U)$ is stable under relabeling. Indeed $U$ is stable by the fresh letter test, and to conjugate a relabeled word by an arbitrary word we can first conjugate by a string of distinct fresh letters and then relabel. It follows that $M\subset U$.

In $K_N^{++}$ impose the equality projection at distance $m$ and the returns $T_a(w)$ for $w\in S$ and fresh $a$. The projection gives exactly the generators $aV$ for stabilizers, since the other gaps retrace their steps or give inverses. The returns give the readings of $S$ and their internal gaps with end corrections. At a turn the path retraces itself. Thus the resulting stabilizers are precisely $H_a(S)$ by the factorization above, and all full readings are trivial.

Add the chosen sublist as rows. Their internal gaps are already available, and the cyclic gap across the cut follows from these and the full reading in $M$, by comparing successive marked prefixes around the row. Hence we have exactly $M,H_a(S)$. The charge tests give the prescribed classical version. The period is $m$, since $a^m\in H_a(S)$ and all degrees there are divisible by $m$. Finally diamonds on paths of distinct fresh letters have trivial gaps and full readings, and give every comparison by relabeling. We can therefore take $E_{ab}=F$ throughout.
\end{proof}

There is an alternative description of the choice of $M$ which avoids generating lists. For this we adapt the renaming of \cite{normal}. Think of the elements of $F$ as the vertices of the Cayley tree. We mark the edge from $h$ to $hc$ by $(c,hH_c)$. In particular the step from $h$ to $hc^{-1}$ has mark $(c,hc^{-1}H_c)$.

Choose an arbitrary map
\[
 \lambda:\coprod_c F/H_c\ \longrightarrow\ I ,
\]
where $I$ is our alphabet and we retain the name $c$ of each component. Starting at $g$, replace each letter of a string by the name assigned to the mark of its edge, keeping the sign. Write $L_g(w)$ for the reading so obtained. The use of the lower end guarantees that immediate reversals cancel. Thus the reading depends only on the group element, and we have
\[
 L_g(vw)=L_g(v)L_{gv}(w)
\]
for all $v,w\in F$. On a path all visits to one letter have the same mark by the internal gap condition.

\begin{prop}\label{renaming}
For every $U$ of Theorem~\ref{subchoices}, the maps $L_1$ restrict to endomorphisms of $N(U)$. The second choices are exactly the normal subgroups $M$ of $F$ contained in $N(U)$, invariant under these endomorphisms and having the $2$ prescribed gcd's.
\end{prop}
\begin{proof}
Every generator of $B(S)$ is a relabeling of a path. Indeed the internal gaps in a member of $S$ pass the stabilizer tests by construction, and the extra letters in a corrected string $V^{-\alpha} X W^\beta$ are fresh. After a relabeling the occurrences of each original letter still have the same mark, even if several original letters now have a common label. Hence $L_g(B(S))\subset B(S)$ for every starting point.

In a product of the generators of $H_c$ and their inverses every completed factor brings us back to $gH_c$. In a factor $cV$ or its inverse the indicated $c$ is therefore read at $(c,gH_c)$. The remaining $m-1$ letters can be renamed arbitrarily. This proves
\[
 L_g(H_c)\subset H_{\lambda(c,gH_c)},\qquad L_g(U)\subset U .
\]
For the second assertion use a fresh $c$ and prescribe the name of its mark arbitrarily.

The core $N(U)$ acts trivially on every component, so $L_1$ is multiplicative there. For $n\in N(U)$ take $vnv^{-1}$ with $v$ a string on distinct fresh letters. Its reading after renaming belongs to $U$. The last part retraces the first on the marks, since $n$ acts trivially. We can assign the first part any prescribed conjugator by choosing the signs and the fresh names. On the middle part translate the naming by $v$ so as to obtain $L_1(n)$. This puts every conjugate of $L_1(n)$ in $U$, as desired.

For a subgroup constructed in Theorem~\ref{subchoices}, a conjugate of a relabeled generator is sent to a conjugate of another relabeling by the same retracing argument. Conversely, in any spelling of an element of an invariant $M$ give distinct names to distinct marks. The new word belongs to $M$. Between successive visits to one mark the original reading between lower ends belongs to $H_c$. By the first inclusion above its new reading is in the stabilizer of the new name. Thus the new spelling is a path. Its charges pass the numerical tests, and relabeling gives back the original spelling. Ordinary relabelings are included by choosing one name per component. This proves the assertion.
\end{proof}

For example take $m>1$ and $U=\ker(c:F\to\mathbb Z_m)$, using $c$ here for total charge modulo $m$. This first subgroup is obtained by taking all strings on distinct letters of charge divisible by $m$. The marks record just a letter and a residue. At $l=2$ we can use $\Omega_{k,m}$ together with the positive row having separate pairs at each residue, giving the required gcd's. Now try for $M$ the normal closure, with relabelings, of
\[
 a^k,\qquad a^2 b^{-2}.
\]
It satisfies both gcd conditions and is contained in the core. But we can change just the first $a$ of $a^2b^{-2}$ to a fresh letter, since the $2$ positive steps have different residues. The resulting word fails even the parity test. Thus ordinary relabeling invariance does not suffice.

\section{Choosing the crossings}\label{sec10}

Fix $U,M$ as in Theorem~\ref{subchoices}. Write $E(R)$ for the crossings of rows in $R$, taking double cosets with the fixed $H_a$, relabelings, inverses with reversed ends and $H_a$ at equal ends.

As in \cite{normal}, a spelling is rigid in a subgroup if it reads in the subgroup and no proper refinement of its blocks does. Every spelling reading there is a relabeling of a rigid one by maximal splitting, without free cancellation.

For a return $T_a(w)$ with $w$ rigid in $U$, call a letter of $w$ essential if renaming it throughout to a fresh letter changes $[w]$ modulo $M$. For a diamond $D_{ab}(w)$ on a path use instead $H_a[w]H_b$. Take fresh ends. Inessential letters can be changed simultaneously without changing the value in question. Indeed first rename them successively to distinct fresh letters, applying the previous substitutions to each equality. Now relabel these new letters arbitrarily.

Each letter lies at one residue, by the return lift in Theorem~\ref{subchoices} and by the path condition respectively. The ends $A,B$ are at $0,c(w)$ modulo $m$.

\begin{defn}\label{joiningrule}
Form $w_0$ at each residue, making the same changes on all copies of the path.
\begin{enumerate}
\item If there are essential letters, join inessential neighbors to them until only essential names remain, taking the first available pair each time.
\item If there are marked ends but no essential letters, join all visits to an end, preferring $a$.
\item If neither is present, give all visits there one new name, different for different residues.
\end{enumerate}
\end{defn}

We first determine the compulsory crossings.

\begin{thm}\label{leastedges}
Let $R$ consist of the equality projection at distance $m$, bent to one row, all spellings rigid in $M$, and the returns $T_a(w_0)$ for $w$ rigid in $U$ with $a$ fresh for $w$. Inside $K_N^{++}$ these rows define the largest family with the given subgroups. The least system of comparisons is $E^{min}=E(R)$.
\end{thm}
\begin{proof}
Take any solution. The projection is available by Lemma~\ref{join}. For a rigid spelling in $M$, a lift by Lemma~\ref{markedlifts} must have the prescribed blocks, since giving separate names to separate blocks still gives a word in $M$.

For a rigid string in $U$ lift its return with a fresh end. By the argument of Theorem~\ref{subchoices} the first path, with its blocks separately named, reads in $U$. Thus by rigidity we have exactly the blocks of $w$ on this path. The row reads $A w A v^*$ with $[w]=[v]$ modulo $M$. Every essential letter in $w$ must occur in $v$, since otherwise renaming it would leave $[v]$ unchanged.

Apply the rule of Definition~\ref{joiningrule} to the first path, using Lemma~\ref{join}. In the last case of the rule we first join just the visits in this path. Double the interval from the last leg of the first $A$ to the first leg of the second $A$. The marked letter and every retained essential letter meet the complement, so they are shared with the mirror. At each residue of the last kind join the $2$ copies of its single block across the seam if necessary. This is possible because the seam is at residue zero and the residue in question has no marked end. We obtain precisely $T_a(w_0)$.

We have thus imposed only compulsory rows. The rigid spellings give $M$ by maximal splitting and relabeling. The marked pairs of each return give $[w_0]\in H_a$, even if $a$ occurs in $w_0$, by comparing their lower ends. Since $[w_0]=[w]$ modulo $M$, maximal splitting now gives all of $U$ in each $H_a$. The equality projection supplies $aV$, hence we have the exact stabilizers by Lemma~\ref{padding}. The crossing tests give the stated minimum.
\end{proof}

Notice the last possibility in Definition~\ref{joiningrule}. In the normal case every visit is at the same residue as the end $a$, so it never occurs. Take instead $m=3$ and $w=xy$ on different letters between $A,B$. Then the $4$ trips in the diamond give
\[
 \renewcommand{\arraystretch}{1.2}
\begin{array}{|c|cccccccccccc|}
 \hline
 \text{pair or step}&A&x&y&B&y^{-1}&x^{-1}&A&x&y&B&y^{-1}&x^{-1}\\ \hline
 \text{residue}&0&0&1&2&1&0&0&0&1&2&1&0\\ \hline
\end{array}
\]
If both letters are inessential we can absorb $x$ into $a$. The visits to edge $1$ must still be accounted for. There is no marked end on that edge. In a lift of this diamond the $4$ occurrences over $y$ might have different names, and we will have to join them.

For the optional crossings the role of the $4$ copies of the path is important. One comparison between the ends must account for all the comparisons required by the other letters.

\begin{lem}\label{onediamond}
Let $w$ be any path for the chosen subgroups and $a,b$ distinct fresh ends. For every solution with these subgroups we have
\[
 [w]\in E_{ab}\quad\Longleftrightarrow\quad D_{ab}(w_0)\text{ belongs to the category},
\]
where $w_0$ is obtained by the diamond rule of Definition~\ref{joiningrule}.
\end{lem}
\begin{proof}
First work in the solution with all $E_{ab}=F$ of Theorem~\ref{subchoices}. The original diamond has trivial full word, the internal gaps are available by assumption and the turns retrace the path. The comparisons at successive marked pairs of either end are trivial as well. Thus the diamond belongs to this category. All the indicated joins can be performed by Lemma~\ref{join}. For the second case work from the adjacent marked pair on each trip, and in the last case join all visits to that residue on the $4$ trips together. Thus $D_{ab}(w_0)$ passes the full word and gap tests for every solution. Its comparison at the ends gives $[w]$ up to the fixed double coset, proving one implication.

Suppose now that $[w]\in E_{ab}$ in a given solution. By Lemma~\ref{markedlifts} we have a row
\[
 A\,W_1\,B\,W_2^*\,A\,W_3\,B\,W_4^*
\]
with its blocks separately named, where each $W_i$ becomes $w$ under one and the same relabeling. None of the paths uses the marked letters. The $4$ readings $[W_i]$ belong to the same double coset between $H_a,H_b$, by comparing the marked prefixes at the $2$ ends.

A name missing from one of the $4$ paths can be changed throughout without changing this common double coset, since we can use the path missing it as representative. If all the names mapping to a letter of $w$ were missing from at least one path each, we could change them simultaneously to fresh names and then relabel. This would allow us to change that letter of $w$ without changing its double coset. Thus each essential letter has a block over it meeting all $4$ paths.

Choose one such block per essential letter. At a residue with neither essential letters nor a marked end, join all its visits on the $4$ trips into one block by Lemma~\ref{join}. Keep this block too. These are the only joins we need to perform in the lift. The chosen blocks cross one another, by taking visits alternately on the $4$ trips, and they cross both ends. The ends themselves cross.

Relabel the comparisons by the original maps $W_i\to w$ followed by $w\to w_0$. This is well defined since all positions joined in the lift have the same final name. Every block of this last row is represented, and every pair of different blocks has thus been compared. Since the full word and gaps have already been checked, one comparison per crossing pair suffices by Proposition~\ref{tests}. This proves the other implication.
\end{proof}

We can now form a countable partially ordered set using just $U,M$. For every path $w$, including the empty one, take distinct fresh ends and put
\[
 B_w=E^{min}\cup E(\{D_{ab}(w_0)\}).
\]
Discard $E^{min}$ itself and identify equal systems. Order the remaining ones by componentwise inclusion and denote this set by $\mathcal P_m(U,M)$. Each $B_w$ is realized by adding the one indicated diamond to $R$, since its full word and gaps are already available. By Lemma~\ref{onediamond}, for any solution with comparisons $E$ we have
\[
 B_w\subset E\quad\Longleftrightarrow\quad [w]\in E_{ab}
\]
with distinct fresh $a,b$. This includes the test for discarding a system.

\begin{thm}\label{lower}
For each pair $U,M$ of Theorem~\ref{subchoices} the families are in order reversing bijection with the lower sets $J$ of $\mathcal P_m(U,M)$. The crossing system is
\[
 E=E^{min}\cup\bigcup_{B\in J} B .
\]
Together with $M$ and the $H_a$ of Lemma~\ref{padding} this gives the category by the $3$ tests of Proposition~\ref{tests}.
\end{thm}
\begin{proof}
Take the compulsory rows and add a diamond for each member of $J$. Their comparisons give exactly the displayed union, since the stabilizers are unchanged. Conversely, for a given family take the lower set of all $B_w$ contained in its crossing system.

To see that these account for every crossing, choose a gap at $a$ with $b$ through and read to the first $b$ inside it. In the resulting arc $a^e X b^f$ the string $X$ avoids both ends. Use the path
\[
 w=V^{-\delta(-e)} X W^{\delta(f)}
\]
with fresh padding as in Lemma~\ref{padding}. Its internal gaps occur in $X$, and its double coset is that of the original comparison. Thus this comparison is supplied by $B_w$ or is compulsory. Relabelings and inverses give the whole system.

Finally, if $B_v$ is contained in the displayed union, its comparison at fresh ends belongs to some one member, since it is absent from the minimum. The comparison test gives $B_v\subset B_w$ for some $B_w\in J$, hence $B_v\in J$. This proves both inverse assertions and the order statement.
\end{proof}

This proves \hyperref[introD]{Theorem D}. In particular we can take unions and intersections of lower sets at fixed subgroups. The comparison test is what permits this conclusion, since a diamond can involve many crossings besides the one between its ends.

In the last example of Section~\ref{sec9} the crossing choice disappears. Suppose $U$ consists of all words of charge divisible by $m$. Take a path of $m$ distinct positive letters $b_1,\ldots,b_m$. Its spelling is rigid in $U$. Every letter is essential modulo $M$, since otherwise a change of name would give a relation with an individual exponent $1$. Thus its return is compulsory. The marked block crosses all the $b_j$ and the comparisons have degrees
\[
 0,1,\ldots,m-1 .
\]
Since every $H_a$ equals $U$, these comparisons give all double cosets after relabeling. Hence $E^{min}_{ab}=F$ for all ends and the partially ordered set is empty. In this example the sole remaining choice is the diagonal group.

\section{Restriction to one residue}\label{sec11}

Let us come back to restriction to one residue. We use $G$ for the original family, $\mathcal C$ for its category and $Q$ for the family of $\mathcal D=R_m(\mathcal C)$. Denote the fundamental matrices and their row sums by
\[
 u=(u_{ij}),\quad v_i=\sum_j u_{ij},\qquad
 x=(x_{ij}),\quad w_i=\sum_j x_{ij}
\]
respectively. We show that the passage from $G$ to $Q$ has a simple interpretation on the coordinate algebras.

Here and in Section~\ref{sec12} we allow again the classical version $\mathbb Z_k H_N^l$ of Corollary~\ref{other}. In this case $Q$ is a normal easy liberation of $\mathbb Z_{k/m}H_N^l$. Indeed the proof of Proposition~\ref{restrict} uses the $s$-block with $s=k/m$ and retains the individual block charges, now of gcd $l$. The construction of Theorem~\ref{adjunction} works too, using the positive $s$-block of the normal family. The parity assumption on $s$ in Definition~\ref{signed} can thus be dropped when $l$ is odd.

\begin{thm}\label{slice}
For any $m-1$ indices $h_1,\ldots,h_{m-1}$, repetitions allowed, we have an injective $C^*$-algebra map
\[
 C(Q_N)\ \longrightarrow\ C(G_N),\qquad
 x_{ij}\ \longrightarrow\ u_{ij}v_{h_1}\ldots v_{h_{m-1}} .
\]
It carries the range projections of $x$ to the corresponding range projections of $u$.
\end{thm}
\begin{proof}
Put $V=v_{h_1}\ldots v_{h_{m-1}}$ and $y_{ij}=u_{ij}V$. The assertion is immediate for $m=1$. Otherwise $y$ is biunitary, and $q_{ij}V=Vp_{ij}$ by Lemma~\ref{transport} and summation. Thus $y$ has normal partial isometries as entries, with range projections $p_{ij}$ and row sums $v_i V$.

Take a partition $\sigma$ in $\mathcal D$. Realize it at edge zero of a row in $\mathcal C$, as in Proposition~\ref{restrict}. On edge zero use arbitrary row assignments constant on its blocks. On every other edge $r$ assign the row $h_r$ throughout. This is possible since every block is confined to one edge.

In any walk from vertex zero back to vertex zero, the product of the assigned row sums is obtained by reading just the visits to edge zero, substituting $v_i V$ at each positive step and $(v_i V)^{-1}$ at each negative one. Indeed insert the path going back to zero in the complementary tree after each such step and its inverse before continuing. On the tree a closed walk cancels freely. In particular a positive visit contributes $v_i$ followed by $V$, and a negative one contributes $V^{-1}$ followed by $v_i^{-1}$.

This applies to the whole row. It applies also between the lower ends of any $2$ visits to edge zero, which are both at vertex zero. The end corrections in $\Delta$ include just the steps needed to start and finish there. Thus the full word and gap tests for $\sigma$ on $y$ follow from those on $u$. A crossing in the restriction is still a crossing in the original row, giving the last test as well. This proves existence by Proposition~\ref{tests}.

For injectivity take $m$ tensor copies of $C(Q_N)$, numbered modulo $m$, and let $z$ implement the cyclic shift in the crossed product by $\mathbb Z_m$. Denote the copies by superscripts in parentheses. The matrix
\[
 \widetilde u_{ij}=x_{ij}^{(0)}z
\]
is biunitary and fixes the rows of $L_m(\mathcal D)$. Indeed moving the powers of $z$ to the right places each entry or adjoint in the copy given by its lower height. The final power is one and distinct copies commute, so the equations hold by restriction. In particular this is a model of $G_N$, since $\mathcal C\subset L_m(\mathcal D)$.

Under this model the proposed images become
\[
 x_{ij}^{(0)}w_{h_1}^{(1)}\ldots w_{h_{m-1}}^{(m-1)} .
\]
They lie in the tensor algebra. Apply the counit on every copy except the first to recover $x_{ij}$. This proves injectivity.
\end{proof}

Here we use the full algebras and their counits. We make no assertion about the coproduct of $y$.

For example, at $m=2$ each matrix $(u_{ij}v_h)$ gives a copy with the same supports. Thus commutativity of the range projections can be tested on a single copy. Let us consider the orders of \cite{normal}.

\begin{defn}\label{twoorders}
Write $d(G),t(G)$ for the least positive integers $d,t$ satisfying respectively
\[
 [v_h^d,p_{ij}]=0,\qquad v_i^t=v_j^t
\]
for all indices in all dimensions, and similarly for $Q$.
\end{defn}

These orders exist since $v_i^k=1$ by the full reading of a positive row. Each set of exponents is a subgroup of $\mathbb Z$. The support period $m$ concerns only $h=i$ in the first equation.

\begin{thm}\label{scale}
The orders of the $2$ families are related by
\[
 d(G)=m d(Q),\qquad t(G)=m t(Q).
\]
In particular we have $m\mid d(G)\mid lm\mid t(G)\mid k$ and all such chains occur.
\end{thm}
\begin{proof}
We have $m\mid d(G)$. Take all $h_r=h$ in Theorem~\ref{slice}. Then $w_h$ maps to $v_h^m$, with the supports unchanged. Faithfulness gives the first equality.

Suppose $v_i^n$ is independent of $i$. Use the shift model of Theorem~\ref{slice} and cancel the final $z^n$. Applying the counit on all but one copy shows that the corresponding power of $w_i$ is independent of $i$, with exponent the number of visits to this edge in $n$ positive steps. If $m$ does not divide $n$ we obtain $2$ consecutive exponents. This is impossible since $l\mid t(Q)$ by the classical version. Thus $m\mid n$ and $t(Q)\mid n/m$.

Conversely put $b=t(Q)$. By Theorem~\ref{slice} the element
\[
 (v_{i_1}\ldots v_{i_m})^b
\]
is independent of the first index, with all others fixed. Cyclically moving the first $j-1$ factors to the end amounts to conjugation by a unitary independent of $i_j$. Thus the element is independent of every index. Taking constant tuples gives the other divisibility, hence equality.

Apply \cite{normal} to $Q$, with independent phase order $l$ and scalar order $k/m$. This gives the remaining divisibilities. Conversely realize $d/m\mid l\mid t/m\mid k/m$ by a normal family as in \cite{normal}, and lift by Theorem~\ref{adjunction}. Restricting recovers that family, so both orders are as claimed.
\end{proof}

For example, with $l=2,k=12$ we obtain the following possibilities. In each row we can combine any listed $d$ with any listed $t$.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|c|c|c|}
\hline
$m$ & $d$ & $t$ & Scalar order of $Q$\\ \hline
$1$ & $1,2$ & $2,4,6,12$ & $12$\\ \hline
$2$ & $2,4$ & $4,12$ & $6$\\ \hline
$3$ & $3,6$ & $6,12$ & $4$\\ \hline
$6$ & $6,12$ & $12$ & $2$\\ \hline
\end{tabular}
\end{center}
Thus the normal family gives more information than the support period alone, even at maximal period.

At the lower end of the range for $d$ we can say exactly what information is still needed. The subgroup $U$ here is the one in Theorem~\ref{lower}.

\begin{cor}\label{smallperiod}
If $d(G)=m$ then $G$ is determined by $m$ and the marked diagonal groups. More precisely
\[
 U=\ker(c:F\to\mathbb Z_m),\qquad E_{ab}=F
\]
for all $a,b$, with $c$ the total charge modulo $m$.
\end{cor}
\begin{proof}
Take $P_t$ as in Lemma~\ref{transport}. Conjugation by each $v_h$ carries $P_t$ to $P_{t+1}$ for $0\leq t<m-1$. Since $v_h^m$ commutes with $P_0$, the last step carries $P_{m-1}$ back to $P_0$. Thus every word of charge divisible by $m$ belongs to $U$. The reverse inclusion follows by assigning all letters to the row being tested. The last example of Section~\ref{sec10} gives the assertion about $E$.
\end{proof}

\section{Scalars and braid relations}\label{sec12}

What does the common power measure here? The entries of $u$ can have square zero, as in the shift model of Section~\ref{sec2}. To remove scalars we take powers of the entries of $u^{\otimes m}$, where we have normality by Theorem~\ref{length}.

\begin{prop}\label{common}
Let $t=t(G)$ and $t\mid n\mid k$. The element $c=v_i^n$ is a central unitary of order $k/n$. For every entry $w$ of $u^{\otimes m}$ we have
\[
 w^{n/m}=ww^*c .
\]
In particular imposing $c=1$ amounts to adjoining $\Omega_{n,m}$ to the category.
\end{prop}
\begin{proof}
The common power commutes with every $v_i$, and with every $p_{ij}$ since $m\mid n$ and we can use the corresponding row. We have $v_i^k=1$ and the scalar matrices give the exact order. By the proof of Theorem~\ref{scale} the $n/m$-th power of any row sum of $u^{\otimes m}$ is $c$. Multiply by the range projection of one entry, using the normal orthogonal supports in that row. This gives the formula. Finally $\Omega_{n,m}$ is the positive $n/m$-block on this tensor power, and its equation gives the assertion by summing in the row.
\end{proof}

Write $\mathbb Z_k J_N$ for the family obtained by multiplying the fundamental matrix of $J_N$ by an independent commuting scalar of order $k$. This is the tensor complexification of Gromada \cite{gromada}. We use the rescaling argument of \cite{normal}.

\begin{thm}\label{remove}
For $t\mid n\mid k$ let $J$ be obtained by adjoining $\Omega_{n,m}$ to the category of $G$. Then
\[
 G_N=\mathbb Z_k J_N,\qquad (m(J),d(J),t(J))=(m(G),d(G),t(G)),
\]
where $m$ denotes the support period. The classical version of $J_N$ is $\mathbb Z_n H_N^l$.
\end{thm}
\begin{proof}
The classical equation is that the common scalar has $n$-th power one, since $l\mid n$. Multiplying the matrix of $J_N$ by a scalar of order $k$ preserves the equations of $G_N$ by their charges. Conversely in any irreducible representation of $C(G_N)$ the central element $c$ of Proposition~\ref{common} is a scalar $\lambda$ with $\lambda^{k/n}=1$. Take $z\in\mathbb Z_k$ with $z^n=\lambda$. Multiplying the representing matrix by $z^{-1}$ preserves all the equations and sets $c=1$. Thus this representation factors through $C(\mathbb Z_k J_N)$. Irreducible representations separate points, giving equality. Multiplication by the independent scalar leaves all $3$ tests for $m,d,t$ unchanged, as desired.
\end{proof}

Conversely adjoining scalars to an easy family retains exactly the fixed spaces of charge divisible by the scalar order and makes the others zero. This follows by evaluating the scalar independently. In particular for $lm\mid n\mid k$ we have inverse operations
\[
 J_N\ \longrightarrow\ \mathbb Z_k J_N,\qquad
 G_N\ \longrightarrow\ G_N\text{ with }\Omega_{n,m}\text{ imposed}
\]
between all solutions at scalar order $n$ and period $m$, and those at scalar order $k$ and period $m$ with $t\mid n$. Indeed in $\mathbb Z_k J_N$ the common $n$-th power is just $z^n$, with $z$ the scalar. Setting it equal to one leaves the $n$-th roots, already present in $J_N$.

We can now complete the proof of \hyperref[introE]{Theorem E}.

\begin{cor}\label{minimalpower}
For $l=2$ and $m\geq2$, the easy liberations of $\mathbb Z_k H_N$ of period $m$ with $t=2m$ are in order preserving bijection with the orthogonal easy families between $H_N$ and $H_N^+$. The correspondence is cyclic lifting at period $m$ followed by adjoining $\mathbb Z_k$.
\end{cor}
\begin{proof}
Take $n=2m$ in Theorem~\ref{remove}. The resulting $J$ is given by Theorem~\ref{main}. Conversely a cyclic lift at this period has $t=2m$ by Theorem~\ref{scale}, and adjoining scalars preserves it. To see the inverse directly, the alternating tests of Theorem~\ref{main} all have charge zero. Thus they recover the orthogonal category even after adjoining the scalars. Both operations preserve the order.
\end{proof}

In particular we have a unique answer if we ask for noncommuting range projections in some dimension, at fixed $k,m$ and $l=2$. Indeed these projections are the same in the copy of the normal family in Theorem~\ref{slice}. By \cite{normal}, among normal easy liberations of $\mathbb Z_r H_N^s$ with $s\mid r$, noncommuting supports occur precisely for $\mathbb Z_r H_N^{s+}$. Here $r=k/m$ and $s=2$, so $Q_N=\mathbb Z_{k/m} H_N^+$, with common power order $2$. Thus $t=2m$. In Corollary~\ref{minimalpower} the alternating tests now give $H_N^+$, since they are precisely the alternating tests on the normal restriction. At $m=1$ this is the normal result itself. Conversely the range projections for $H_N^+$ need not commute, as seen on a magic matrix with $2$ diagonal blocks of size $2$ using noncommuting projections.

To compare an arbitrary family with the lift of its restriction, we can therefore use $d$ and $t$ only to locate the problem. Indeed both orders agree for these $2$ families by Theorem~\ref{scale}. To distinguish them we have to look at the way the residues occur together. Recall the test from Section~\ref{sec6},
\[
 \renewcommand{\arraystretch}{1.2}
\begin{array}{|c|rrrrrrrr|}
 \hline
 \text{sign}&+&+&-&-&+&+&-&-\\ \hline
 \text{letter}&a&b&c&a&d&c&b&d\\ \hline
\end{array}
\]
Here the restriction to one edge pairs consecutive visits, while that to the other edge pairs the outside visits and the inside visits.

Let us finish with the braid relation of \cite{normal}. We will obtain $2$ different families with exactly the same normal restriction and the same orders, even when the larger value $d=2m$ occurs.

\begin{prop}\label{braid}
Take the category generated by the alternating $4$-block, $\Omega_{8,2}$ and the row obtained from
\[
 R=a^2 b^2 a^2 b^{-2}a^{-2}b^{-2}
\]
by substituting $a\to ac$, $b\to bc$, with inverses taken in reverse order. Then the classical version is $\mathbb Z_8 H_N$, the orders are $(m,d,t)=(2,4,8)$, and the category is strictly contained in the independent lift of its restriction.
\end{prop}
\begin{proof}
The row and block charges give $8,2$ as gcd's. The gap in $\Omega_{8,2}$ and the shift model give period $2$. Let $\mathcal D$ be the normal category generated inside $K_N^+$ by $R$ and the positive $4$-block. The restrictions of the substituted row are $R$ and a single balanced block on $12$ legs. The latter is fixed by any normal matrix of partial isometries, by column orthogonality and cancellation on the support. Thus all the generators belong to $L_2(\mathcal D)$. Conversely the restrictions supply $R$ and the positive $4$-block, and the restriction category is normal. This proves $R_2(\mathcal C)=\mathcal D$. Its orders are $d=2,t=4$ by \cite{normal}, giving the asserted orders by Theorem~\ref{scale}.

To separate the $2$ families take $u=diag(x,y)$ in the group algebra of the permutations of $0,\ldots,7$, with
\[
 x=(0\,1\,2\,3\,4\,5\,6\,7),\qquad y=(0\,1\,3\,4\,2\,6\,7\,5).
\]
Multiply from right to left. The elements $A=x^4$, $B=y^4$, $C=(xy)^2$ are involutions and
\[
 AC=(0\,3\,5)(1\,7\,4),\qquad BC=(0\,3\,6)(1\,7\,2).
\]
Also $(yx)^2=x^{-1}Cx$. Thus every product of $2$ diagonal entries has fourth power one. For $c$ assigned $y$ the $2$ possible squares in the braid relation are $C,B$. For $c$ assigned $x$ they are $A,x^{-1}Cx$. Since $x$ commutes with $A$, both products have cube one. Thus both pairs satisfy the braid relation. Equal choices are automatic. This checks all the defining rows.

Finally in the row $\tau$ of Section~\ref{sec6} assign $y$ to $a,b$ and $x$ to $c,d$. The reading is
\[
 y y x^{-1} y^{-1} x x y^{-1} x^{-1}=(0\,6)(3\,4).
\]
Thus $\tau$ is absent, whereas both its restrictions are dual pairings. This proves strict inclusion.
\end{proof}

\end{document}